\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=167mm,top=22mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.55em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Small divisors in several complex variables},pdfsubject={Capacity thresholds and sharp Gevrey losses in linearization}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}
\newcommand{\1}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\PP}{\mathbb P}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cp}{\operatorname{Cap}}
\newcommand{\hd}{\dim_{\rm H}}

\newcommand{\cN}{\mathcal N}
\newcommand{\cS}{\mathcal S}

\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\newcommand{\ttor}{\mathbb T}
\newcommand{\logs}{\log^+}

\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Small divisors in several complex variables\par}
\medskip
{\large Capacity thresholds and sharp Gevrey losses in linearization\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For diagonal multipliers in complex dimension $n\ge2$ the
non-Brjuno set has full local capacity in the mixed region
at the critical kernel $r^{2-2n}(\log(1/r))^n$. Its Hausdorff
measure for $r^{2n-2}(\log(1/r))^{-n-1}$ is locally infinite there.
Both statements persist through a further logarithmic correction
of order one. We give exact series tests for general doubling
corrections in the logarithmic variable. On the divergent side
one may impose superexponential small divisors, even after
countably many changes of parameters. On the convergent side the normalized terms of
the Brjuno sum have a sharp counting law, valid outside a single
exceptional set even for weights decaying more slowly than
any positive power.

We also consider the same analytic nonlinear part at all multipliers.
For independent uniform complex coefficients, almost surely the
set of superexponential nonresonant multipliers admitting analytic
linearization has Hausdorff dimension at most $2n-4$. In dimension
two it is empty. In dimension $n$, a list of $n$ fixed nonlinear parts
suffices to witness divergence at every such multiplier.
For formal linearization we compare the infimal Gevrey order with
the upper limit of the individual logarithmic losses divided by
$q\log q$ at degree $q$.
For every analytic nonlinear part the upper factor is $n$ on
the unit torus and $n-1$ off it. For one random nonlinear part
the lower factor is one outside an exceptional set of controlled
dimension. Almost surely we determine the joint dimensions for
all positive finite rates between these bounds.
Each step past an integer factor costs one dimension on the
torus and two in the mixed region.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{The thresholds}\label{s:main}

For $\lambda=(\lambda_1,\ldots,\lambda_n)\in\C^n$, $n\ge2$, put
\begin{equation}\label{e:omega}
 \Omega(\lambda,M)=
 \min_{\substack{k\in\Z_{\ge0}^n,\ 2\le |k|_1\le M\\ 1\le j\le n}}
           |\lambda^k-\lambda_j|,\qquad
 L(M)=\logs\big(1/\Omega(\lambda,M)\big).
\end{equation}
Here $\lambda^k=\prod_i\lambda_i^{k_i}$, $|k|_1=\sum_i k_i$,
and an exact resonance gives $L(M)=\infty$. Write
\[
 \cN=\left\{\lambda:\sum_{a\ge1}2^{-a}L(2^a)=\infty\right\},
 \qquad
 \cS=\left\{\lambda\text{ nonresonant}:
                \limsup_{M\to\infty}L(M)/M=\infty\right\}.
\]
Thus $\cS\subset\cN$. The first set is the complement of the
Brjuno set in \cite[Definition~1.1]{AR}. The positive part in
$L$ does not change the divergence test. We will work locally in
the open set
\[
 \cM=\{\lambda\in(\C^*)^n:
             \min_j|\lambda_j|<1<\max_j|\lambda_j|\},
\]
called the mixed region. In each of the regions where all moduli
are strictly below one or all are strictly above one, with no
zero coordinates, only exact resonances can belong to $\cN$.

\subsection{Capacity and Hausdorff measure}

Write $D=2n$, $m=D-2$ and $t(r)=\max(1,\log(1/r))$.
Call a function $B$ on $[1,\infty)$ doubling if it is continuous,
positive and nondecreasing, with $B(2t)\le C B(t)$ throughout.
Use the dyadic series
\begin{equation}\label{e:series}
             S(B)=\sum_{a\ge0}\frac{2^{(n+1)a}}{B(2^a)} .
\end{equation}
For a doubling $F$ set
\begin{equation}\label{e:k}
 P_F(r)=r^{-m}F(t(r)),\qquad A_F(t)=tF(t).
\end{equation}
We use $P_F(0)=\infty$. For a probability $\mu$ put
\[
 I_F(\mu)=\iint P_F(|x-y|)\dd\mu(x)\dd\mu(y),\qquad
 \cp_F(E)=\sup_{\supp\mu\subset E,\ \supp\mu\ {\rm compact}}I_F(\mu)^{-1},
\]
with zero for the empty supremum. For a doubling $G$ tending to
infinity let
\[
                       h_G(r)=r^m/G(t(r))\quad(r>0),\qquad h_G(0)=0.
\]
We use Hausdorff measure $\cH^{h_G}$ with countable covers and
diameters as arguments. A law is called small at gauge $h$ if
$\sup_x\mu(B(x,r))/h(r)\to0$ as $r\downarrow0$.

\begin{theorem}\label{t:main}
The following tests hold independently.
\begin{enumerate}
\item If $S(A_F)<\infty$, then $\cp_F(\cN)=0$.
If $S(A_F)=\infty$, then for every bounded nonempty open
$U\subset\cM$,
\begin{equation}\label{e:full}
             \cp_F(U\cap\cS)=\cp_F(U).
\end{equation}
Each finite-energy probability carried by $U$ can be approximated
weakly and in energy by probabilities of compact support in
$U\cap\cS$, small at gauge $h_{A_F}$.
\item If $S(G)<\infty$, then $\cH^{h_G}(\cN)=0$.
If $S(G)=\infty$, then $\cH^{h_G}(U\cap\cS)=\infty$ for every
such $U$. A compact subset already has infinite measure.
\end{enumerate}
In both divergent cases one can replace $U\cap\cS$ by
\begin{equation}\label{e:pull}
                \bigcap_i \Phi_i^{-1}(\cS),
\end{equation}
where $U$ is any bounded nonempty open subset of $\R^D$ and
$\Phi_i: U\to\cM$ are countably many local bi-Lipschitz
homeomorphisms onto open sets. The convergence conclusions hold
also for the set where $\sum_{a\ge1}(2^{-a}L(2^a))^p$ diverges for
\emph{some} $p>0$.
\end{theorem}

Here and below weak approximation in energy includes convergence
of the scalar energies to the energy of the given law. It is
stronger than positivity or equality of capacities.
The theorem allows the approximating laws in \eqref{e:full} to
have infinite $h_{A_F}$-measure on every Borel set of positive
mass.

For example, use $F(t)=t^\sigma$ and $G(t)=t^\delta$,
$\sigma\ge0$, $\delta>0$. The two divergent ranges are exactly
\[
                     \sigma\le n,\qquad \delta\le n+1 .
\]
This answers the question in \cite[Remark~4.6]{BR} concerning
sharpness of the estimates in \cite[Theorem~1.4]{AR}. On sets
of diameter at most $e^{-1}$ the kernel in \cite{AR} coincides
with ours. For zero capacity one may localize to countably many
such balls, using positivity and restriction. On compact pieces the same conclusions hold for the finite
ball covers in \cite[Section~2.1]{AR}, by enlargement and
compactness. For arbitrary sets countable covers are essential
on the zero side: a dense subset of a ball cannot have zero
cost for finite covers at these gauges.

At the two endpoints one can take, for large $t$,
\begin{equation}\label{e:log}
 F(t)=t^n(\log t)^b,\qquad G(t)=t^{n+1}(\log t)^b.
\end{equation}
The divergent range in both cases is $b\le1$. There is no change
of criterion at the next iterated logarithms. For example, at
$b=1$ another factor $(\log\log t)^c$ gives the same cutoff at
$c=1$.

\subsection{How fast does the Brjuno sum converge?}
Normalize the terms with a harmless baseline and put
\begin{align}
 Y_a&=2^{-a}(1+L(2^a)),\qquad
 N_K=\#\{a\ge1:Y_a\ge2^{-K}\},\label{e:N}\\
 \tau&=\limsup_{M\to\infty}
        \frac{\log(1+L(M))}{\log M}.\label{e:tau}
\end{align}
The baseline ensures $N_K\ge K$. When $L$ is eventually positive
it can be omitted without changing the limits below, since then
the two normalizations differ by bounded factors.

\begin{theorem}\label{t:frequency}
Suppose $S(B)<\infty$, with $B=A_F$ for capacity or $B=G$ for
Hausdorff measure, and put
\begin{equation}\label{e:tauB}
          \tau_B=\frac{n+1}{\displaystyle
                 \liminf_{t\to\infty}\frac{\log B(t)}{\log t}} .
\end{equation}
Then $0<\tau_B\le1$. Outside a single set of zero capacity or
measure, respectively, $\tau\le\tau_B$ and
\begin{align}
 N_K&\le 2K+\log_2 K+O(1),\label{e:upperN}\\
 \liminf_{K\to\infty} N_K/K&=1,\qquad
 \limsup_{K\to\infty} N_K/K=1+\tau .\label{e:limits}
\end{align}
At all these points, simultaneously for every finite
nondecreasing $\phi:[0,\infty)\to[0,\infty)$,
\begin{equation}\label{e:weights}
     \sum_{a\ge1}\phi(Y_a)<\infty
        \quad\Longleftrightarrow\quad
                    \int_0^1\phi(t)\frac{\dd t}{t}<\infty .
\end{equation}
The set of Brjuno multipliers with $\tau=\tau_B$ and
\eqref{e:limits} has full local capacity or locally infinite
measure, respectively, in $\cM$, with the same approximation,
compact subset and countable preimage assertions as in
Theorem~\ref{t:main}.
\end{theorem}

For example, in \eqref{e:log} with $b>1$, the non-Brjuno set
has zero cost but the upper limit $2$ in \eqref{e:limits} is
attained on a set of full local capacity or locally infinite
measure. Examples in \eqref{e:weights} include
$\phi(t)=(\log(1/t))^{-s}$ near zero for $s>1$. The distinction
between a full-capacity set and the complement of a set of
zero capacity matters here.

\subsection{A fixed nonlinear part}

Let $\Lambda=\operatorname{diag}(\lambda_1,\ldots,\lambda_n)$.
Fix any holomorphic germ $f$ at $0\in\C^n$, vanishing to order
at least two. Consider
\begin{equation}\label{e:random}
        z\longmapsto \Lambda z+f(z)+
              \sum_{|k|_1\ge q_0} a_k z^k,\qquad q_0\ge2,
\end{equation}
where all scalar entries of the vectors $a_k\in\C^n$ are
independent and uniform in the unit disk. The added series is
holomorphic on the open unit polydisk. The same sample is used
for every $\lambda$. The initial jet below $q_0$ is arbitrary.

\begin{theorem}\label{t:random}
For $r\ge1$ take $r$ independent samples in \eqref{e:random},
allowing different fixed germs and starting degrees. Let
$\cE_r$ consist of the $\lambda\in\cS$ at which all $r$ germs
are holomorphically linearizable. Almost surely
\begin{equation}\label{e:exception}
 \hd\cE_r\le 2n-2-2r,\qquad
 \hd(\cE_r\cap\ttor^n)\le n-1-2r ,
\end{equation}
where $\ttor=\{|z|=1\}$ and a negative bound means emptiness.
In dimension two $\cE_1$ is empty almost surely.
\end{theorem}

In particular, for each $n$, one can fix $n$ nonlinear parts
such that at every $\lambda\in\cS$ at least one corresponding
germ fails to linearize. For one sample the exceptional
dimension bound is already strictly below $m$. Hence the same
zero and full tests as in Theorem~\ref{t:main} hold almost surely
for the actual set of failures of linearization in $(\C^*)^n$.
On the convergence side we use Brjuno's theorem, in the form
\cite[Theorem~1.2]{Rai} with dyadic indices. On the divergence
side remove the exceptional set using \eqref{e:exception}. We give a direct proof of Theorem~\ref{t:random}
in Section~\ref{s:end}.

The arithmetic condition $\cS$ is stronger than divergence of
the Brjuno sum. Theorem~\ref{t:random} makes no assertion of
necessity of the Brjuno condition for a prescribed polynomial or
at every non-Brjuno point.

\subsection{The cost in formal linearization}

For a nonresonant $\lambda\in(\C^*)^n$ let
$H(z)=z+O(|z|^2)$ be the formal solution of
$F_\lambda\circ H=H\circ\Lambda$, where
$F_\lambda(z)=\Lambda z+g(z)$ and $g$ is any holomorphic germ of
order at least two. For a list of $r$ such germs take the maximum
over all the solutions, and put
\begin{equation}\label{e:M}
 M_q=\max\left(1,\max_{\substack{2\le |k|_1\le q,\ 1\le j\le n\\
                                  1\le l\le r}}
          |H^{(l)}_{jk}|^{1/(|k|_1-1)}\right),
\end{equation}
using ordinary Taylor coefficients. Define
\begin{equation}\label{e:rates}
 \alpha=\limsup_{q\to\infty}\frac{L(q)}{q\log q},
 \qquad
 \gamma=\limsup_{q\to\infty}\frac{\log M_q}{\log q},
 \qquad
 h(\lambda)=
 \begin{cases}
 n & \lambda\in\ttor^n,\\
 n-1 & \lambda\notin\ttor^n .
 \end{cases}
\end{equation}
Thus $\gamma$ is the infimum of the orders $s\ge0$ for which
all the degree $j$ coefficients are bounded by $C^j(j!)^s$ for
some $C$. Indeed $\log(j!)\sim j\log j$, and taking the running
maximum in \eqref{e:M} does not change this upper limit.
The value $\gamma=0$ allows divergent series.

\begin{theorem}\label{t:g}
The following assertions hold on the nonresonant set.
\begin{enumerate}
\item For every list of analytic germs,
$\gamma\le h(\lambda)\alpha$.
\item For $r$ independent samples as in \eqref{e:random}, almost
surely, except on a set with the two dimension bounds in
\eqref{e:exception},
\begin{equation}\label{e:inverse}
             L(q)\le(q-1)\log M_q+O_\lambda(q)
                   \qquad(q\ge2).
\end{equation}
In particular $\gamma\ge\alpha$. In dimension two there are
no exceptions, even for $r=1$.
\end{enumerate}
\end{theorem}

In particular, off the torus in dimension two, a single random
nonlinear part almost surely gives $\gamma=\alpha$ at every
nonresonant multiplier. On the torus the factor can be as
large as two. We make no claim that the infimal Gevrey order
is attained.

\subsection{The dimension cost of a larger Gevrey order}

For one germ write
\[
        E(a,b)=\{\lambda\in(\C^*)^n\text{ nonresonant}:
                                 \alpha=a,\ \gamma=b\}.
\]
The two bounds in Theorem~\ref{t:g} have different quantifiers.
The next theorem gives the full range between them for the
\emph{same} nonlinear part.

\begin{theorem}\label{t:spectrum}
For one sample in \eqref{e:random}, almost surely the following
holds simultaneously for all $0<a\le b<\infty$. Set
$j=\lceil b/a\rceil$. Then
\begin{align}
 \hd(E(a,b)\cap\ttor^n)&=n-j
               &&(1\le j\le n),\label{e:reallevel}\\
 \hd(E(a,b)\setminus\ttor^n)&=2(n-j)
               &&(1\le j<n).\label{e:complexlevel}
\end{align}
Outside the indicated ranges the respective sets are empty.
In \eqref{e:reallevel} the dimension is attained in every
nonempty relatively open part of the torus, and in
\eqref{e:complexlevel} in every nonempty open part of $\cM$.
In each case the Hausdorff measure at the stated dimension is
not $\sigma$-finite there. The upper bounds and emptiness hold
for every analytic nonlinear part.
\end{theorem}

Thus, for example, on the three-torus a ratio $b/a$ equal to
two gives dimension one. An arbitrarily small increase forces
dimension zero, with uncountably many parameters still present.
We do not classify the possible exceptional levels $b<a$.

The distinction between analytic convergence and finite Gevrey
order can itself be measured by a critical series. Write
\[
        S_{\rm G}(B)=\sum_{Q=1,2,4,\ldots}
                \frac{Q^{n+1}}{B(Q\log(eQ))}.
\]
\begin{corollary}\label{c:gev}
For one sample, almost surely the two tests and the approximation,
compact subset and preimage assertions of Theorem~\ref{t:main}
hold for the set of nonresonant multipliers where the formal
solution has no finite Gevrey order, using $S_{\rm G}$ in
place of $S$. They also hold for each of the sets where
$\gamma>s$ or $\gamma\ge s$, simultaneously for all $s>0$.
At the two endpoints in \eqref{e:log}, the divergent range for
these tests is $b\le -n$.
\end{corollary}

\subsection{Previous results and method}

Akramov and Rakhimov \cite{AR} gave the upper bounds for
$\sigma>n$ and $\delta>n+1$ in several complex dimensions. In one
dimension Bazarbaev and Rakhimov \cite[Theorem~1.2]{BR} obtained
the exact logarithmic Hausdorff and capacity exponents for the
non-Brjuno set of real angles. For refinements of the kernel in
one dimension see also Akramov and Ashirov \cite{AA}. In dimensions
$n\ge2$ we use the fact that a complex resonance is described by
two real linear forms with the same integer vector. One of the
integer targets has to be positive. This imposes a cone restriction,
which explains the role of the mixed region.

The geometric part of the lower bound is related to the mass
transference principle of Beresnevich and Velani \cite{BV},
its extension to arbitrary open sets by Koivusalo and Rams
\cite{KR}, and the large intersection results of He \cite{He}.
For our purpose it is useful to transfer a probability itself.
Averages of replacements at separated scales control its energy
and its mass in every ball simultaneously. This gives a direct
proof including the critical energy and the compact supports.
For the upper bound one must control the sum of many moderate
approximations. At each threshold we show that all sufficiently
deep hits come from just one plane, outside a small exceptional
set. This avoids any extra logarithmic factor.

For each fixed multiplier in $\cS$, the existence of a
nonlinearizable germ is classical. See
\cite[Theorem~18 and OP17]{Aba} for the distinction from
general failure of the Brjuno condition.
For linearization, P\'erez-Marco \cite[Theorem~1]{PM} proved a
convergence or general divergence alternative for polynomial
families with fixed nonresonant linear part. Here the multipliers
are the varying parameters. We compare two truncated conjugacies directly,
allowing the nonlinear coefficients to differ in the last degree.
This avoids division by any earlier small divisor. To obtain
\eqref{e:inverse} with coefficient one, we count boxes in the
joint space of multipliers and possible coefficients. A
semialgebraic estimate handles arbitrarily many orders of
magnitude of the last divisor in the same count.

For Gevrey linearization on the torus, Carletti
\cite[Theorem~1.1]{Car} gave a sufficient Bruno--$s$ condition
involving a sum over scales.
For a related small-divisor count using cuts at the nearest
marked subtrees see \cite[Proposition~5.6 and Lemma~6.1]{FMS}.
Here we ask what the size of
\emph{individual} divisors alone tells us. We group the
denominators of a composition tree by logarithmic accuracy
and contract all the nearest marked subtrees at once.
The number of deep groups is limited by an integer rank.
To see the full loss from this rank we construct nested
near-resonances that contribute multiplicatively to one
Taylor coefficient. Their normals are chosen in a triangular
integer basis. The construction works inside every mixed open
set, and a finite grid at each stage suffices for the entire
continuum of prescribed pairs $(a,b)$.

Throughout, $\lesssim$ allows a constant depending on the fixed
dimension, functions and bounded coordinate patches, never on
the indices being summed. Balls use the Euclidean metric.

\section{The cost of a resonance tube}\label{s:tube}

\subsection{Basic facts}
Every doubling function used here satisfies
\begin{equation}\label{e:poly}
           B(t+v)\le C B(t)(1+v/t)^C
           \qquad(t\ge1,\ v\ge0)
\end{equation}
by iteration. Thus $P_F$ is locally integrable on $\R^D$ and
$h_G(r)/r^D\to\infty$. Changing distances by bounded factors
changes either cost by bounded factors, including in local
bi-Lipschitz coordinates. In particular we can test capacity
zero in these coordinates. For the full capacity assertion we
will perform the approximation in the original coordinates.

We recall two direct facts about the capacity. For Borel sets the
same supremum is obtained using probabilities carried by the set.
Indeed one can restrict any finite-energy competitor to compact
subsets of mass tending to one and normalize. Also capacity is
countably subadditive on Borel sets. Split a probability between
the pieces, giving them masses $p_j$. Its energy is at least
\[
     \sum_{j:p_j>0} \frac{p_j^2}{\cp_F(E_j)}
                             \ \ge\ \frac1{\sum_j\cp_F(E_j)}.
\]
Here a positive mass on a set of capacity zero gives infinite
energy. We may therefore use the usual convergent series argument
for limsup sets with either capacity or Hausdorff covers.

\subsection{Local estimates}
Let $H$ be an affine $m$-plane in $\R^D$.
For $a\in H$ define
\[
        W(a,R,T)=B(a,R)\cap\{x:\dist(x,H)<e^{-T}\}.
\]
The following estimate accounts for the extra logarithm in
$A_F$.

\begin{lemma}\label{l:tube}
For large $T$ and $e^{-T/4}\le R\le1$,
\begin{equation}\label{e:cost}
   \cp_F(W(a,R,T))\asymp R^m/A_F(T).
\end{equation}
There is a cover by sets of diameter $O(e^{-T})$ of total
$h_G$-cost at most $C R^m/G(T)$. Both upper bounds hold for the
closed tube as well.

A probability $\nu$ of bounded Lebesgue density, with compact
support inside $W(a,R,T)$, can be chosen with
\begin{align}
 I_F(\nu)&\le C R^{-m}A_F(T),\label{e:law-energy}\\
 \nu(B(x,r))&\le C R^{-m}G(T)h_G(r)\qquad (x\in\R^D,\ r>0).
 \label{e:law-gauge}
\end{align}
\end{lemma}

\begin{proof}
Cover the tangential disk at scale $e^{-T}$ to get the Hausdorff
bound. At each scale $s=e^{-u}$ with $T/2\le u\le 3T/4$, we can
partition the tube into at most $C(R/s)^m$ parts of diameter at
most $s$. Thus every probability $\mu$ there satisfies
\[
      (\mu\times\mu)\{|x-y|\le e^{-u}\}\ \gtrsim\ R^{-m}e^{-mu}.
\]
For integer $u$ in this range,
\[
 \sum_{T/2\le u\le 3T/4}e^{mu} F(u)\1_{\{r\le e^{-u}\}}
                              \lesssim P_F(r)
\]
by a geometric sum, since $m>0$. Integrate and use
$F(T/2)\asymp F(T)$ to obtain $I_F(\mu)\gtrsim R^{-m}T F(T)$.

For the reverse estimate take the product of uniform laws on a
closed tangential disk of radius $R/3$ and a closed normal disk
of radius $e^{-T}/3$. Then
\begin{equation}\label{e:two}
   \nu(B(x,r))\lesssim (r/R)^m\min(1,r^2 e^{2T}).
\end{equation}
This gives \eqref{e:law-gauge} by \eqref{e:poly}, since for
$t(r)>T$ the factor $e^{-2(t(r)-T)}$ absorbs the polynomial
increase of $G$. Summing the kernel over the shells
$e^{-u-1}<r\le e^{-u}$, $u=0,1,\ldots$, gives a potential
bound by a constant times
\[
 R^{-m}\left(1+\sum_{0\le u\le T} F(u+1)
                   +\sum_{u>T} F(u+1)e^{-2(u-T)}\right)
        \lesssim R^{-m}T F(T).
\]
This proves \eqref{e:law-energy} and completes the proof.
\end{proof}

In particular, countably many smooth complex hypersurfaces cost
zero in both tests, by local graphs and then $T\to\infty$.
We will discard the coordinate hyperplanes and the countably many
exact resonances, which are planes in local logarithmic coordinates.

\section{Simultaneous transfer of energy and ball bounds}\label{s:transfer}

We give the version needed for this problem. The open sets below
will later be unions of thin tubes. The auxiliary balls can be
much larger than the widths of the tubes.

\begin{lemma}\label{l:transfer}
Let $U\subset\R^D$ be bounded and open. Let $O_i\subset U$ be a
sequence of open sets and $h=h_G$. For each $i$ and each compact
$K\subset U$ suppose there is a constant $C$ with the following
property. Almost every point of $K$ for Lebesgue measure belongs
to arbitrarily small balls $B\subset U$ equipped with probabilities
$\nu_B$ of bounded Lebesgue density and compact support in
$B\cap O_i$, satisfying
\begin{equation}\label{e:transfer}
 \nu_B(B(y,r))\le C h(r)/|B|,\qquad I_F(\nu_B)\le C/|B|.
\end{equation}
Here $|B|$ denotes volume. The density bound itself can depend on
$B$. Then each finite-energy probability carried by $U$ is a
weak limit, with convergence of energies, of probabilities small at
gauge $h$ and compactly supported in $\bigcap_i O_i$.

If the energy assumption and conclusion are omitted, the same
statement holds for all probabilities carried by $U$. In particular
some compact subset of $\bigcap_i O_i$ has infinite $\cH^h$-measure
when $U$ is nonempty.
\end{lemma}

\begin{proof}
We first treat a probability $\mu$ of bounded density, of compact
support $K\subset U$. Fix a single open constraint $O_i$.
We claim there are bounded-density probabilities $\beta_j$ on
compact subsets of $O_i$, supported within distance $o(1)$ of $K$,
such that
\begin{equation}\label{e:bounded}
 \beta_j\Rightarrow\mu,\qquad
 \sup_{j,x,r}\frac{\beta_j(B(x,r))}{h(r)}<\infty,\qquad
 \sup_j I_F(\beta_j)<\infty .
\end{equation}
In the energy-free version ignore all energy estimates.

Use only auxiliary balls meeting $K$ and of radius below $\eta$.
By the $5r$ covering lemma applied to the triples of the balls
one can select disjoint $3B$ such that the $15B$ cover almost all
of $K$. Take a finite subfamily covering mass at least $1-\eta$
and partition the covered part measurably among the $15B$.
Send the mass $p_B$ of each part to $\nu_B$ and normalize at the
end. We have $p_B\lesssim_\mu |B|$. Displacements are at most
$16\eta$, proving weak convergence as $\eta\downarrow0$.

For a test ball of radius $r$, contributions from balls of radius
at most $r$ come from within $17r$ of its centre and sum to
$O_\mu(r^D)$ before normalization. At most one larger ball can
meet the test ball by disjointness of the triples. For it use
\eqref{e:transfer}. Since $r^D=o(h(r))$ at zero and the total
mass is bounded, this proves the middle bound in \eqref{e:bounded}.
The sum of the self-energies is at most
$C\sum p_B^2/|B|\lesssim_\mu1$. For different balls the new
distances are at least one ninth of the original distances.
Indeed if $d$ is the distance of the centres, the sum of their
radii is at most $d/3$, so new distances are at least $2d/3$
and old distances at most $6d$. The kernel at one ninth the
distance is bounded by a constant times the original kernel.
This proves the last bound.

We improve \eqref{e:bounded} by taking finite averages. Put
\[
  d_h(\nu,\mu)=\sup_{x,r}
       \frac{|\nu(B(x,r))-\mu(B(x,r))|}{h(r)} .
\]
For $r\ge a>0$ the quotients for $\beta_j,\mu$ tend uniformly
to zero. For bounded radii this follows from the displacement
estimate, the lost mass and the uniform smallness of the
$\mu$-mass in thin annuli. For unbounded radii use
$h(r)\to\infty$. On the other hand, for fixed $j$ the quotients
tend uniformly to zero as $r\downarrow0$ by the density bounds.
For any $\eps>0$ choose a subsequence and
$a_0>a_1>\cdots>0$ so that for its $l$-th term the quotient is at
most $\eps$ except possibly for $a_l<r<a_{l-1}$. One can begin
with $a_0=1$, choosing each term sufficiently late and then its
lower cutoff. The first $N$ terms therefore have average $\gamma$
satisfying
\begin{equation}\label{e:average}
                       d_h(\gamma,\mu)\le\eps+C_\mu/N .
\end{equation}

The same subsequence can ensure that energies between distinct
terms are within $2\eps$ of $I_F(\mu)$. Indeed the potential of
each fixed law of bounded density is continuous on bounded sets
by local integrability and continuity of translation in $L^1$.
Use weak convergence, first against the potential of $\mu$ and
then against those of the finitely many earlier terms. Combined
with \eqref{e:bounded}, this gives
$|I_F(\gamma)-I_F(\mu)|\le2\eps+C'_\mu/N$.
All selected terms may be taken arbitrarily close to $\mu$ weakly
and supported in a prescribed neighbourhood of $K$.

Apply the one-step result successively, using errors in $d_h$,
weak distance and energy of arbitrarily small sum. For weak
distance one may use the bounded Lipschitz metric. At each step
keep the support inside the interior of the previous compact
neighbourhood, then choose a new compact neighbourhood inside
that interior and the current open constraint. The weak limit
$\lambda$ is carried by their compact intersection. By lower
semicontinuity its energy is at most the initial energy plus the
total error. For every open ball we have
\[
  \lambda(B(x,r))\le\mu_j(B(x,r))+
           h(r)\sum_{l\ge j}d_h(\mu_{l+1},\mu_l)
\]
where $\mu_j$ are the successive probabilities. Let $r$ tend to
zero for fixed $j$, then let $j$ increase. Thus $\lambda$ is
small at gauge $h$. Every positive-mass part has infinite
$\cH^h$-measure by covering it with sets of small diameter and
using the bound on balls of twice that diameter.

Finally, compact restrictions and then convolution with normalized
volume on small balls approximate an arbitrary initial probability
in $U$. For finite energy the convolutions preserve energy in the
limit. Indeed, at original distance $d>4r$, for smoothing radius
$r$, the averaged kernel is at most $C P_F(d)$. At $d\le4r$ it is
at most
\[
         C r^{-D}\int_0^{6r} P_F(u)u^{D-1}\dd u
                      \lesssim P_F(r)\lesssim P_F(d)
\]
by \eqref{e:poly}. Apply dominated convergence off the diagonal.
Taking total errors tending to zero gives the assertion, including
energy convergence by the opposite semicontinuity inequality at
the original law.
\end{proof}

\section{Producing resonances in a positive cone}\label{s:lower}

\subsection{A metric lemma for two real forms}
Write $d=n-1$. Let $V$ be an open rectangular box of positive
volume with closure in
$\{p\in\R^d:p_j>0,\ 1<\|p\|_\infty<2\}$. In the following,
$Q$ runs through powers of two. Write $\|x\|_{\ttor}$ for
distance to the nearest integer.

\begin{lemma}\label{l:metric}
If $0<\psi_Q\le1/4$ and $\sum_Q Q^d\psi_Q^2=\infty$, then for
almost every $(\alpha,\beta)\in\R^{2d}$ there are infinitely
many $Q$ with some $p\in QV\cap\Z^d$ satisfying
\begin{equation}\label{e:metric}
           \max(\|p\cdot\alpha\|_{\ttor},
                \|p\cdot\beta\|_{\ttor})<\psi_Q .
\end{equation}
\end{lemma}
\begin{proof}
For $d=1$ use Gallagher's simultaneous approximation theorem,
as in \cite[Theorem~1]{KG} with one integer variable and two
forms. The function of the positive denominator is $\psi_Q$
on $QV$ and zero elsewhere. One may put a positive summable
sequence elsewhere and discard those hits by Borel--Cantelli.
There are $\asymp Q$ denominators on the chosen intervals.

For $d\ge2$ restrict to primitive vectors in $QV$. Their number
is asymptotic to $|V|Q^d/\zeta(d)$, by inclusion-exclusion on
the common divisor. Indeed, for divisor $k$ the count divided
by $Q^d$ tends to $|V|/k^d$ and is bounded by $C_V/k^d$.
Distinct vectors so retained are linearly independent in pairs.
Use Lebesgue probability modulo one in each variable. The image
under the two integer rows of any such pair is uniform on the
two-torus by surjectivity and translation invariance. Thus the
events in \eqref{e:metric} are pairwise independent with
probabilities $4\psi_Q^2$. Their sum diverges. The variance of
the number of hits in any finite block is at most its mean,
which proves infinitely many hits almost surely.
\end{proof}

\subsection{Straightening the two equations}
Use a bounded logarithmic chart
\[
              \lambda_i=\exp(2\pi i(x_i+i y_i)).
\]
After permuting coordinates assume $y_n\ne0$ and some $y_j$ has
opposite sign to $y_n$. With primes denoting the first $d$ entries
put
\begin{equation}\label{e:chart}
       \alpha=-y'/y_n,\qquad \beta=x'+\alpha x_n.
\end{equation}
These variables, together with $x_n,y_n$, give local bi-Lipschitz
coordinates. At least one coordinate of $\alpha$ is positive.
In a sufficiently small patch we can fix $V$ as in
Lemma~\ref{l:metric} with
\begin{equation}\label{e:positive}
          c Q\le p\cdot\alpha\le C Q\qquad(p\in QV).
\end{equation}
Indeed choose the other components of a positive vector
sufficiently small before taking the box.

For integers $b,l$ consider the $m$-plane
\begin{equation}\label{e:plane}
          p\cdot\alpha=b,\qquad p\cdot\beta=l.
\end{equation}
If it meets the patch or is sufficiently close, $b$ is positive
and comparable to $Q$ by \eqref{e:positive}, and $|l|\lesssim Q$.
Writing $v=(p,b)$, $z=x+i y$ gives the identity
\begin{equation}\label{e:identity}
     v\cdot z-l=p\cdot\beta-l+(b-p\cdot\alpha)(x_n+i y_n).
\end{equation}
Every point in the patch at distance at most $e^{-T}$ from
\eqref{e:plane}, $T\ge 3\log Q$ and $Q$ large, therefore satisfies
\begin{equation}\label{e:new}
 |\lambda^{v+e_j}-\lambda_j|\lesssim Qe^{-T}
             \quad(1\le j\le n),\qquad |v|_1+1\asymp Q.
\end{equation}
In particular all the required multi-indices are allowed in
\eqref{e:omega}. We used $e_j$ for the $j$-th standard basis
vector.

\subsection{Proof of the divergent assertions}
Take $B=A_F$ for the energy assertion, $B=G$ for the pure
Hausdorff assertion, and suppose $S(B)=\infty$. There are
$T_Q$ such that
\begin{equation}\label{e:slow}
 Q\le T_Q\le Q^2,\qquad T_Q/Q\to\infty,\qquad
              \sum_Q Q^{n+1}/B(T_Q)=\infty .
\end{equation}
For each fixed integer $c\ge1$ the series with $T_Q=cQ$ still
diverges by doubling. Take successive finite blocks of sum at
least one for $c=1,2,\ldots$, increasing the block endpoints
to ensure $Q\ge c$ throughout.

Put $\rho_Q=B(T_Q)^{-1/2}$ and
$\psi_Q=\min(1/4,Q\rho_Q)$. The series of
Lemma~\ref{l:metric} diverges since $d+2=n+1$.
Thus almost every point of our patch is within $C\rho_Q$ of
planes \eqref{e:plane} for infinitely many $Q$. This uses
orthogonal projection in the two separate blocks of variables
and $|p|\ge Q$. By \eqref{e:poly} and \eqref{e:slow},
$\rho_Q\to0$ and $\rho_Q\ge e^{-T_Q/4}$ eventually.

For clarity consider first the identity map on $U\subset\cM$.
Use countably many chart patches of the above kind, with a common
degree upper bound $C Q$ in \eqref{e:new} on each patch.
One can use the same $T_Q$ in all patches. To make the required
open constraints independent of patch constants use, for each
integer $a\ge1$,
\[
 O_a=\{\lambda\in U: \exists M\ge a,\ \Omega(\lambda,M)<e^{-a M}\}.
\]
For fixed $a$ and sufficiently large $Q$ in a fixed patch, all
the thin tubes there satisfy this constraint by \eqref{e:new}.
At a point of the enlarged tube, choose the nearest point $u$
on the plane. A ball of radius a sufficiently large constant
times $\rho_Q$ about $u$ contains both the point and
$W(u,\rho_Q,T_Q)$. Work inside the patch by taking $Q$
large. The probability of Lemma~\ref{l:tube} satisfies the
required estimates \eqref{e:transfer} for $h_B$, since
\begin{equation}\label{e:match}
               \rho_Q^{-m} B(T_Q)=\rho_Q^{-D}.
\end{equation}
For $B=G$ we use just the ball estimate. Passing to the
$\lambda$-coordinates we may enclose the image of the auxiliary
ball in a ball of comparable radius. The estimates persist by
bounded distortion. The density is still bounded since
bi-Lipschitz maps preserve upper volume bounds up to constants.
For each compact subset of $U$, finitely many smaller patches
suffice, as required in Lemma~\ref{l:transfer}.

For \eqref{e:pull} apply the same argument in the coordinates of
each $\Phi_i$ on each of its local patches. Use the countably
many open constraints indexed by $(i,a)$. For each constraint
the estimates are in the original $U$, with its Euclidean kernel
and gauge. The constant may depend on $i$ and the compact set.
After transfer, discard the preimages of exact resonances.
They have zero $\cH^{h_B}$-measure and hence zero mass for the
resulting laws. Compact restrictions of mass tending to one
preserve smallness at $h_B$ and approximate in energy when it is
required. The remaining points satisfy \eqref{e:pull}, proving
the divergent assertions of Theorem~\ref{t:main}.
\hfill$\square$

\section{The cost of a second approximation}\label{s:upper}

We prove the convergent assertions of Theorem~\ref{t:main}
and the counting bounds in Theorem~\ref{t:frequency}.
The principal issue is to sum the losses in the Brjuno series
without enlarging the test \eqref{e:series}. All the estimates
are local in bounded logarithmic coordinates $z=x+i y$.

\subsection{Heights and normalized errors}
Discard the exact resonances and the coordinate hyperplanes.
Consider the distinct affine planes
\begin{equation}\label{e:integer}
          H=\{z:v\cdot z=l\},\qquad
           v\in\Z^n\setminus\{0\},\quad l\in\Z,
          \qquad q(H)=\|v\|_\infty .
\end{equation}
Use primitive $(v,l)$ modulo sign, and only planes within
distance one of the fixed bounded patch. Thus $|l|\lesssim q(H)$
and there are $O(Q^{n+1})$ planes of height in $[Q,2Q)$.
We may also discard all the planes themselves by
Lemma~\ref{l:tube}. Write
\[
    T_H(z)=\logs(1/\dist(z,H)),\qquad
    u_H(z)=T_H(z)/q(H).
\]
For $M\ge2$,
\begin{equation}\label{e:max}
       L(M)\le C+\max_{H: \,q(H)\le M+1}T_H(z)
\end{equation}
with zero for an empty maximum. Indeed a sufficiently small
divisor has $v=k-e_j$ and gives
$|v\cdot z-l|\lesssim |\lambda^k-\lambda_j|$ for some integer $l$,
by the local inverse of the exponential at one. Divide by the
length of the normal to get distance. Making the integer data
primitive does not change this distance. Thus different multiples
require only one entry in the maximum. We record a refinement.
If $L(2^a)$ is large, choose the plane from an actual divisor
attaining this value. With $v$ the original, possibly nonprimitive,
normal, its distance is comparable to
$\Omega(\lambda,2^a)/|v|$. Consequently
\begin{equation}\label{e:actual}
 q(H)\le2^a+1,\qquad L(2^a)-C\le T_H\le L(2^a)+C(a+1).
\end{equation}
This last upper bound uses an allowed exponent in the original
problem. Arbitrary planes in \eqref{e:integer} need not come
from such exponents.

In either convergence proof write $B=A_F$ or $G$ as appropriate.
By the cost of a set we will mean an upper bound for its capacity
or the cost of a particular Hausdorff cover, respectively. A
summable list of such bounds gives zero on the limsup, provided
the diameters in the covers tend to zero. These estimates can all
be made on a fixed enlargement of the patch.

For each fixed $c>0$ the sets $T_H\ge c q(H)$ at heights
$Q\le q(H)<2Q$ have combined cost at most
\begin{equation}\label{e:single}
              C_c Q^{n+1}/B(Q)
\end{equation}
for large $Q$, by Lemma~\ref{l:tube} with $R=1$ and boundedly
many tangential disks per plane. Thus outside a set of zero
capacity or measure, for each fixed $c>0$ only finitely many
planes have $u_H\ge c$. It suffices to take countably many $c$.

We will show that for a sufficiently large fixed $D_0$,
outside a set of zero capacity or measure, for all large integers
$K$ there is at most one plane with
\begin{equation}\label{e:group}
                  T_H\ge D_0 K,\qquad q(H)\le 4\cdot2^K T_H .
\end{equation}
It is essential here to count distinct planes after the primitive
reduction.

\subsection{Geometry of two planes}
For a set $H$ write $H^{(r)}$ for its closed $r$-neighbourhood.

\begin{lemma}\label{l:second}
Let $u$ be large, $v_*\ge u$, and fix a first plane $H_1$ of
height at most $e^{u/8}$. As $H_2\ne H_1$
runs over the planes of height in $[M,2M)$, the sets
\[
             H_1^{(e^{-u})}\cap H_2^{(e^{-v_*})}
\]
in the bounded patch have combined cost at most
\begin{equation}\label{e:second}
              C e^{-u/8} M^{n+1}/B(v_*)
\end{equation}
for all large $u$. In the Hausdorff case the cover diameters
are $O(e^{-v_*})$.
\end{lemma}
\begin{proof}
Set $R=e^{-u/8}$ and project to $H_2$. The projections lie in its bounded part at
distance at most $2e^{-u}$ from $H_1$. Cover this part by balls
of radius $R/2$ centred there, using a maximal $R/2$-separated
set. A corresponding radius $R$ and thickness $e^{-v_*}$
suffice before projection. By Lemma~\ref{l:tube} each ball
costs at most $C R^m/B(v_*)$, since $R\ge e^{-v_*/4}$.
It remains to bound the total number of selected centres
multiplied by $R^m$ by $C R M^{n+1}$.

First suppose $M\le e^{u/3}$ and put $Q=q(H_1)$. Distinct parallel planes have
distance at least $c/(QM)$. To see this, compare the two
intercepts on an axis at which the first normal has maximum
modulus. They are different rational numbers with denominators
at most $2Q,2M$, and projection onto the unit normal loses at
most a dimensional constant. Thus parallel planes cannot
contribute. For nonparallel normals the sine of the angle is at
least $c/(QM)$ by a nonzero integer minor. On $H_2$, the real
part of the first normalized equation has tangential gradient
of this size or larger. Thus the projected part lies in a real
strip on $H_2$ of width
\[
                 O(QM e^{-u})=o(R).
\]
The disjoint intrinsic balls of radius $R/4$ about the chosen
centres lie in a strip of width $O(R)$ in a bounded region,
giving the required factor $R$ for each $H_2$.

Now suppose $M>e^{u/3}$. Fix just the second normal $v$.
Even allowing all integer intercepts, the planes for this normal
are spaced by $1/|v|$ in the real normal direction. Their
imaginary equation is the same. In the $(m+1)$-dimensional
space given by this imaginary equation, thicken the disjoint
intrinsic balls by $1/(4|v|)$ in each direction along the real
normal. These products are disjoint up to boundaries. They
remain in a bounded region and in a real strip of width
$O(R+1/M)=O(R)$ by the real equation of $H_1$.
Its normalized gradient in that space has length one.
Each product has volume comparable to $R^m/M$. Summing first
over the intercepts, then over $O(M^n)$ choices of $v$, gives
the same bound. Counting some planes more than once in this
last estimate causes no loss.
\end{proof}

\begin{proposition}\label{p:atmost}
For fixed sufficiently large $D_0$, the assertion about
\eqref{e:group} holds.
\end{proposition}
\begin{proof}
Order two different planes satisfying \eqref{e:group} by their
values of $T_H$, and take the dyadic lower endpoints $u,v_*$
of these two values. Then
\[
 u\ge D_0 K/2,\quad v_*\ge u,\quad
 q(H_1)\le 8\cdot2^K u,\qquad q(H_2)\le 8\cdot2^K v_*.
\]
For large $D_0$ and large $K$ the first height is at most
$e^{u/8}$. Fix $u,v_*,H_1$ and sum \eqref{e:second}
over the dyadic $M\le8\cdot2^K v_*$. The total cost is
at most
\[
             C e^{-u/8}\frac{(2^K v_*)^{n+1}}{B(v_*)}.
\]
There are at most $C(2^K u)^{n+1}$ choices of $H_1$.
Sum first over dyadic $v_*\ge u$ and then over dyadic $u$.
The resulting bound is
\begin{equation}\label{e:paircost}
  C\,2^{2K(n+1)}S(B)\!
     \sum_{u\ge D_0 K/2}u^{n+1}e^{-u/8}
       \ \le\ C'\, 2^{2K(n+1)}S(B)e^{-D_0 K/32}.
\end{equation}
This is summable for $D_0$ large enough. The cover diameters
are $O(e^{-D_0 K/2})$ in the Hausdorff case. This proves the
assertion.
\end{proof}

\section{Counting the large terms}\label{s:law}

\subsection{One plane for all the late exceedances}
Work at a point satisfying the conclusion of
Proposition~\ref{p:atmost} and the single-plane conclusion
following \eqref{e:single}. In particular $T_H\le q(H)$ as
soon as $T_H$ is sufficiently large. By \eqref{e:max},
$\tau\le1$.

Fix a large integer $K$. Every $a$ with
\begin{equation}\label{e:late}
           a\ge K+\lceil\log_2 K\rceil+C_1,\qquad
           Y_a\ge2^{-K}
\end{equation}
has $L(2^a)\ge2^{a-K}-1$. Thus the plane chosen
in \eqref{e:actual} has $T_H\ge 2^{a-K}/2\ge D_0K$
and $q(H)\le 4\cdot2^K T_H$, for a suitable fixed $C_1$.
It is the same plane for every such $a$.

If there is a late exceedance, let $b$ be the first one and
write $T=T_H$. By the first occurrence and \eqref{e:actual},
\begin{equation}\label{e:twobounds}
               T\le 2^b+1,\qquad T\le L(2^b)+C(b+1).
\end{equation}
All the late exceedances lie in the interval
\[
                      [b,\ K+1+\log_2 T].
\]
By the first bound in \eqref{e:twobounds} this interval
contains at most $K+O(1)$ integers. Counting also the earlier
indices gives \eqref{e:upperN}. If $\tau<1$, take
$\tau<\theta<1$. By the second bound, for large $b$ we have
$\log_2 T\le\theta b$. Hence there are at most
\[
            K+2-(1-\theta)b\le\theta K+2
\]
late exceedances. This proves the upper bound for the upper
limit in \eqref{e:limits}, including $\tau=1$ by the first estimate.

For the reverse bound, $L$ is nondecreasing. All integers from
$1$ through $K+\lfloor\log_2(1+L(2^K))\rfloor$ are counted by
$N_K$. Computing $\tau$ on dyadic arguments gives the desired
lower bound for the upper limit. The lower limit follows already
if $\tau=0$. If $\tau>0$, take arbitrarily large $a$ with
$L(2^a)>a^3$ and put $K=a^2$. The plane arising at $a$ itself
satisfies \eqref{e:group}, so if there are any late exceedances
at this $K$, the same plane controls them. It has
$T_H\le q(H)\le2^a+1$, giving
$N_K\le K+O(a+\log K)$. This proves \eqref{e:limits}.

Since $N_K\le3K$ eventually, the positive terms $Y_a$ tend to
zero and their decreasing rearrangement at position $j$ is at
most $2^{-\lfloor(j-1)/3\rfloor}$ for large $j$.
Also $Y_a\ge2^{-a}$. Dyadic integration proves
\eqref{e:weights}, with no exceptional set depending on $\phi$.
In particular every positive power is summable. This finishes
all the convergence assertions of Theorem~\ref{t:main}.

\subsection{Sharpness on the convergent side}
Put $\beta=\liminf_{t\to\infty}\log B(t)/\log t$.
It is finite by doubling and at least $n+1$ by convergence and
monotonicity. For $\theta>\tau_B=(n+1)/\beta$,
\begin{equation}\label{e:sped}
                   \sum_{Q\ {\rm dyadic}}Q^{n+1}/B(Q^\theta)
                                    <\infty .
\end{equation}
Indeed one can replace $\beta$ by a slightly smaller exponent
in an eventual power lower bound for $B$. By the single-plane
cover with $T=Q^\theta$, only finitely many planes then have
$T_H\ge q(H)^\theta$, outside a set of zero cost.
Use \eqref{e:max} and countably many $\theta$ to get
$\tau\le\tau_B$.

For $0<\theta<\tau_B$ the series in \eqref{e:sped} diverges.
The lower limit defining $\beta$ is unchanged on
$t=2^{j\theta}$ by monotonicity and bounded ratios of the
successive arguments, so even the summands are unbounded on
a subsequence. Repeat the construction of
Section~\ref{s:lower} with $T_Q=Q^\theta$.
Again $\rho_Q=B(T_Q)^{-1/2}\to0$ and
$\rho_Q\ge e^{-T_Q/4}$ eventually. Equation \eqref{e:new}
gives $L(M)\ge c Q^\theta$ for an integer $M\asymp Q$.
For any fixed $\theta'<\theta$ the tubes thus lie eventually
in each constraint
\[
              \{\lambda:\exists M\ge a,\ \Omega(\lambda,M)
                                               < e^{-M^{\theta'}}\}.
\]
Use Lemma~\ref{l:transfer} with all these constraints for
countably many $0<\theta'<\theta<\tau_B$ approaching $\tau_B$,
and with all the required changes of coordinates. This produces
the same approximation and gauge conclusions on the set where
$\tau\ge\tau_B$ for every image.

Finally discard in each patch the exceptional sets from the
convergence arguments. Each is null for the new law, by finite
energy in the capacity case or the ball bounds in the measure
case. These exceptional sets were obtained from countable unions
and limsups of Borel sets and may be taken Borel. Local
bi-Lipschitz preimages preserve their null cost. Compact
restrictions of mass tending to one now give precisely the last
assertion of Theorem~\ref{t:frequency}.
\hfill$\square$

\section{Comparison without earlier small divisors}\label{s:jets}

Write $g_j(z)=\sum_{|k|_1\ge2} c_{jk}z^k$.
On a fixed compact multiplier patch suppose $|c_{jk}|\le A^{|k|_1}$
for a constant $A\ge1$. Such a bound holds uniformly in the
samples of \eqref{e:random}, for $A$ depending on the prescribed
germs. If there is an analytic conjugacy to the diagonal linear
part we can normalize its derivative to $I$ by precomposition with
a linear map commuting with $\Lambda$. For nonresonant $\lambda$
the formal solution with this normalization is unique. Indeed,
with $q=|k|_1\ge2$ and $P=H_{<q}$ including the linear term,
\begin{equation}\label{e:jet}
 (\lambda^k-\lambda_j) H_{jk}= c_{jk}-Y_{jk}(\lambda),\qquad
 Y_{jk}(\lambda)=-[z^k](g_{j,<q}\circ P).
\end{equation}
The quantity $Y_{jk}$ is the coefficient that would give zero
on the right. It depends only on lower degrees.

\begin{lemma}\label{l:jets}
Let $q\ge2$. At two multipliers $\lambda,\lambda'$ suppose the
normalized conjugacies through degree $q-1$ exist and their
coefficients in degrees $s<q$ are bounded by $M^{s-1}$, $M\ge1$.
Use the same $g_{<q}$ at both points. Then, for $|k|_1=q$,
\begin{equation}\label{e:stability}
 |Y_{jk}(\lambda')-Y_{jk}(\lambda)|
 \le C^q M^{q-1}
     \big(|\lambda'-\lambda|+|(\lambda')^k-\lambda'_j|\big).
\end{equation}
Here $C$ depends only on the dimension, $A$ and the upper
bound for the moduli of the multipliers.
\end{lemma}
\begin{proof}
Rescale by $z\mapsto z/M$, replacing each map $U$ by
$M U(z/M)$. This multiplies the degree $q$ coefficients,
including $Y$, by $M^{1-q}$. We can thus assume $M=1$.

Let $P,P'$ be the truncated conjugacies, $K=P^{-1}\circ P'$,
$G=\Lambda+g_{<q}$ and $G'=\Lambda'+g_{<q}$, with matrices
acting as linear maps. Write $Y,Y'$ for the homogeneous maps
of degree $q$ obtained from \eqref{e:jet}. Modulo terms of
degree $>q$,
\[
              (G+Y)\circ P=P\circ\Lambda,\qquad
              (G'+Y')\circ P'=P'\circ\Lambda'.
\]
In fact we have chosen the missing nonlinear terms precisely
to make the polynomial jets work through degree $q$.
Using $P'=P\circ K$ yields
\begin{align}
 K\circ\Lambda'-\Lambda\circ K
 &\equiv P^{-1}\circ (G'+Y')\circ P'
                 -P^{-1}\circ (G+Y)\circ P' \notag\\
 &\equiv Y'-Y+P^{-1}\circ G'\circ P'
                 -P^{-1}\circ G\circ P'.\label{e:jetdiff}
\end{align}
The last equality uses that $P'$ and $P^{-1}$ are tangent to
the identity. This is where keeping the degree $q$ term in the
comparison is useful.

All bounds needed on the last line are uniform in $q$.
Indeed $P,P',G,G'$ are bounded on a common polydisk, by
summing the coefficient bounds with
$\binom{s+n-1}{n-1}$ monomials per component at degree $s$.
On a smaller polydisk $\|D(P-I)\|\le1/2$, so the inverse is
defined with bounded derivative on a further fixed polydisk by
the contraction mapping theorem. Shrinking the input once more,
$K$ is bounded and the two compositions with $G',G$ in
\eqref{e:jetdiff} differ by at most $C_0|\lambda'-\lambda|$,
since the arguments of $P^{-1}$ differ by $(\Lambda'-\Lambda)P'$.
Take the $jk$ coefficient in \eqref{e:jetdiff}. The left side
is
\[
 ((\lambda')^k-\lambda_j)K_{jk}
   =((\lambda')^k-\lambda'_j)K_{jk}
                     +(\lambda'_j-\lambda_j)K_{jk}.
\]
The last term costs at most $C^q|\lambda'-\lambda|$ by
Cauchy estimates on $K$. Applying the same estimates to the
difference of compositions proves \eqref{e:stability}.
\end{proof}

This is an estimate on two jets. There is no hypothesis of
boundedness on a path between the parameters, or of a lower
bound on any earlier divisor.

\section{Simultaneous analytic divergence}\label{s:end}

We first give a proof using only ordinary tube covers. Work on a
bounded logarithmic patch, either in the full multiplier space
or on its unit torus. Use
\[
              d_*=\begin{cases}
                  2n-2 &\text{in the full space},\\
                  n-1 &\text{on the torus}.
                    \end{cases}
\]
Take $q$ at least the largest of the starting degrees. For
$v=k-e_j$ with $|k|_1=q$, call $i$ available if $v+e_i$ is a
nonnegative multi-index. Write $b$ for the number of available
indices. It equals $n$ if $v$ is nonnegative and one if $v$
has a negative entry, necessarily $-1$. Put
\begin{equation}\label{e:d}
                      d_v(\lambda)=|\lambda^v-1|.
\end{equation}
The divisors at all available indices have moduli
$|\lambda_i|d_v(\lambda)$.

\subsection{A direct count}
Fix an integer $M\ge1$, a large integer $R$ and $\Delta=e^{-Rq}$.
The region $d_v\le\Delta$ can be covered by
$O(q\Delta^{-d_*})$ cells of diameter $O(\Delta)$. Indeed in
logarithmic coordinates it is within distance $O(\Delta)$ of
$O(q)$ planes $v\cdot z=l$, each of dimension $d_*$ in the
space under consideration. Call a cell occupied if there is a
nonresonant point through degree $q$ in it with $d_v\le\Delta$
and $M_q\le M$.

Condition on the coefficients of all $r$ samples below degree $q$.
On the part of the cell with $d_v\le\Delta$ and the required
bounds through degree $q-1$, all the $rb$ predicted coefficients
in \eqref{e:jet} have oscillation at most $C^q M^{q-1}\Delta$
by Lemma~\ref{l:jets}. For occupancy, the corresponding actual
coefficients must be within this bound, up to a fixed factor,
of the predictions. These are $rb$ independent uniform disk
variables plus fixed translations. Thus the conditional
probability of occupancy is at most
\begin{equation}\label{e:ballprob}
                         (C_1^q M^{q-1}\Delta)^{2rb}.
\end{equation}
No measurable choice of a point in a cell is needed. Each section
is empty or contained in the stated product of disks. One can
take closed cells in the multiplier coordinates, intersected with
a compact patch, and exhaust the nonvanishing conditions through
degree $q$ by closed lower bounds. The events are then countable
unions of compact projections.

For every $s\ge0$ with $s>d_*-2rb$ the expected sum over
occupied cells of $(C\Delta)^s$, including all $q,v$ with this
$b$, is finite on taking $R$ large enough. There are only
polynomially many choices of $v$ per degree. For $s>0$ the
limsup thus has zero $\cH^s$-measure. For $s=0$ almost surely
only finitely many cells are occupied.

\subsection{Proof of Theorem~\ref{t:random}}
Use countably many patches, integers $M$ and rational test exponents
$s$, including zero whenever allowed. Each linearizable tuple
has some common bound $M$ by Cauchy estimates. At each point of
$\cS$, for any fixed $R$, divisors with $d_v\le e^{-Rq}$
occur at arbitrarily large degrees $q$. This follows from
\eqref{e:omega} by taking a minimizing multi-index and using
nonresonance. For $b=n$ we have $2rb>d_*$ even with one sample.
The count for $b=1$ gives the bounds in \eqref{e:exception}.

In dimension two the torus bound is already negative for $r=1$.
Off the torus put $y_i=\log|\lambda_i|$. A vector with a negative
entry would require
\[
                |-y_1+q y_2|\lesssim e^{-Rq}
                \quad\text{or}\quad
                |q y_1-y_2|\lesssim e^{-Rq}.
\]
Since at least one $y_i$ is nonzero this is impossible for all
large $q$ at the given point. This proves emptiness.
\hfill$\square$

For one sample the exceptional set on $\cS$ has dimension at
most $m-2$, hence zero $\cH^{h_B}$-measure for every $B$ used in
the divergent cases. The same is true of its countably many local
bi-Lipschitz preimages. As in Section~\ref{s:lower}, remove a
Borel null superset and take compact restrictions. This proves
the assertions for failure of linearization, simultaneously for
all the gauges, kernels, open sets and changes of parameters in
Theorem~\ref{t:main}. For $r=n$ the negative dimension bound
gives the finite family asserted in the introduction.

\section{A covering lemma for semialgebraic sets}\label{s:semi}

In \eqref{e:ballprob} the bound $M$ also affects the size of
the probability. Counting parameter cells of diameter $\Delta$
can therefore lose a fixed fraction of the coefficient in
\eqref{e:inverse}. To keep coefficient one we will cover
parameters and possible coefficients together at a \emph{larger}
scale. A second difficulty is the unbounded range of possible
values of $-\log d_v$ at a fixed degree. We address both issues
here.

All real dimensions in this section are fixed. Say that a family
at index $q\ge2$ has polynomial format if its defining formulas
use $q^{O(1)}$ polynomials of degrees $q^{O(1)}$ and a bounded
total number of real variables, including any quantified ones.
We allow arbitrary real coefficients. All constants in polynomial
bounds may depend on the fixed dimensions and format bounds. We
use two facts.
\begin{enumerate}
\item Projection and Boolean combination of polynomially many
quantifier-free conditions preserve polynomial format, with
quantifiers removable by \cite[Theorem~2.27]{Bas} in fixed
dimension.
\item The number of realized sign vectors (zeros included) of
$S$ polynomials of degree $\le D$ in $p$ real variables is at
most $C_p(1+D)^{C_p}(1+S)^p$, by
\cite[Theorem~5.1]{BPR}.
\end{enumerate}
In the second bound the exponent of $S$ matters.

\begin{lemma}\label{l:radial}
Let $W\subset (0,1]\times\R$ have polynomial format, with
coordinates $(d,y)$. Suppose for some $\eta>0$
\begin{equation}\label{e:ann}
 (d,y),(d',y')\in W,\quad \tfrac12\le d/d'\le 2
                     \quad\Longrightarrow\quad |y-y'|\le\eta .
\end{equation}
Then the projection onto $y$ meets at most $q^{O(1)}$ intervals
of the grid of mesh $\eta$. The bound is independent of $\eta$
and the coefficients in the formula.
\end{lemma}
\begin{proof}
The projection is a union of polynomially many intervals and
points, by elimination and real root counting. It suffices to bound
the length $L$ of any finite open interval $J$ in it by
$q^{O(1)}\eta$.

Write a quantifier-free formula for $W$, adjoining $d-1$ to
the list of polynomials. View each polynomial as a polynomial
in $d$ with polynomial coefficients in $y$. Omit identically
zero polynomials and coefficients. Let $D\ge2$ be a common
polynomial bound for the degrees, the number of polynomials and
the total number of complex roots of the coefficient polynomials,
counted with multiplicities. Cutting $J$ at the real parts of
all those roots leaves a gap of length $\ell\ge L/(D+1)$.
In the central interval of this gap of length $\ell/(10D)$
the modulus of each coefficient varies by a factor at most two.
Indeed the distance to each root is at least $\ell/3$ there,
so the bound follows by factoring, using
$(1+3/(10D))^D<2$.

For each $y$ in this central interval the nonempty $d$-fibre
has positive supremum $d_0\le1$. This supremum is a positive root
of at least one polynomial on our list, since signs are locally
constant away from the roots. There is an allowed $d$ with
$d_0/2<d\le d_0$. At a root, a term of largest absolute value
must be balanced by another of size at least $1/D$ times as
large. Thus for some pair of nonzero coefficients with $i<j$,
\[
          D^{-1}\le |a_j(y)/a_i(y)|\, d_0^{j-i}\le D .
\]
For each polynomial and pair, the possible $d$ therefore lie
in a range of ratio at most $8D^2$. The central interval is
covered, in projection, by polynomially many dyadic $d$-ranges.
Each accounts for a subset of $y$ of diameter at most $\eta$
by \eqref{e:ann}. The asserted bound on $L$ follows.
\end{proof}

\begin{lemma}\label{l:joint}
Consider a set of polynomial format in
\[
          (t,d,Y)\in [-C,C]^p\times(0,1]\times[-C,C]^l .
\]
Assume that, at each fixed $t$, \eqref{e:ann} holds for each
real coordinate of $Y$. For $0<\eta\le1$, the projection to
$(t,Y)$ meets at most
\[
                           q^{O(1)}\eta^{-p}
\]
grid boxes of mesh $\eta$.
\end{lemma}
\begin{proof}
For each coordinate $Y_i$ and each grid interval in its range,
ask whether at $t$ there exists a point with $Y_i$ in that
interval. Eliminate the quantifiers \emph{separately} in each
question. The total number of polynomials in $t$, including the
grid comparisons in the $t$ coordinates, is at most
$q^{O(1)}\eta^{-1}$ and their degrees are $q^{O(1)}$.
Thus at most $q^{O(1)}\eta^{-p}$ sign vectors occur. Each
vector fixes the answers to all questions. By
Lemma~\ref{l:radial}, applied after projection at any representative
$t$, each coordinate has only polynomially many affirmative
answers. There are a bounded number of coordinates, so the possible
boxes for that vector number at most $q^{O(1)}$.
\end{proof}

\section{The inverse estimate for finite jets}\label{s:inverse}

\subsection{Rational dependence and a thin direction}
Fix the lower random coefficients through degree $q-1$ and
work on a compact product of annuli
$0<c\le|\lambda_i|\le C$, or on the unit torus.
Restrict to nonresonance through degree $q-1$.
All the conjugacy coefficients of degrees $<q$ and the
predictions $Y_{jk}$ at degree $q$ are rational functions
of $\lambda$ of degrees bounded by a polynomial in $q$.
To see this, let $D$ be the product of the polynomial divisors
of degrees $2,\ldots,q-1$, over all components. Its degree is
$q^{O(1)}$. For degree $s<q$ we can use denominator $D^{s-1}$
with numerator degree at most $(s-1)\deg D$. Indeed a product
of $l\ge2$ factors of positive degrees adding to $s$ uses only
$D^{s-l}$, leaving room for one division in \eqref{e:jet}.
This also bounds the predictions at degree $q$, with no last
division. The number of coefficients under consideration is
polynomial, even though their expansions can be long.

Fix $v$ as in Section~\ref{s:end} and choose $i$ with
$|v_i|=\|v\|_\infty$. Use the other $n-1$ multipliers as real
parameters $t$ of dimension $d_*$. On the torus take finitely
many bounded rational charts for each circle, for instance
$\pm(1+iu)/(1-iu)$, $|u|\le1$. Cover the original patch by
polynomially many closed boxes of diameter $\le c_0/q$, with
$c_0$ sufficiently small. For two points in one box,
\begin{equation}\label{e:normal}
 |\lambda-\lambda'|\le C_0\big(
        |t-t'|+d_v(\lambda)+d_v(\lambda')\big).
\end{equation}
Indeed the vector of local logarithmic differences $w$ satisfies
$|v\cdot w|\le 1/2$ by the box size, and
$|v\cdot w|\lesssim |e^{v\cdot w}-1|
\lesssim d_v(\lambda)+d_v(\lambda')$ when both errors are
small. Solve for $w_i$ and use $|v_j/v_i|\le1$. For larger errors
enlarge the constant. Logarithms are used only to prove the
estimate. All sets used for counting are defined in the original
coordinates or by the rational charts.

\subsection{Counting all precisions at degree \texorpdfstring{$q$}{q}}
Let $A_0$ be a large constant to be chosen on this patch and put
$\rho=e^{-A_0q}$. We wish to exclude points with
\begin{equation}\label{e:bad}
                    0<d_v(\lambda) M_q^{q-1}\le\rho .
\end{equation}
Write $Y$ for the vector of $rb$ complex predictions at the
available indices, translated by subtracting the corresponding
fixed degree $q$ coefficients of the prescribed germs. Use all real
and imaginary parts. Define the preliminary set by
\begin{equation}\label{e:prelim}
      d=d_v(\lambda)>0,\qquad
      d M_{q-1}^{q-1}\le\rho,\qquad |Y|_\infty\le 2,
\end{equation}
where $M_1=1$ and the last norm is on real coordinates.
These conditions are necessary for \eqref{e:bad} for all large
$q$, since \eqref{e:jet} then puts the random disk coefficients
within $C\rho$ of $Y$. They use only lower random coefficients.

In each box the set of $(t,d,Y)$ in \eqref{e:prelim} has
polynomial format. In particular for each earlier coefficient
of degree $s\ge2$ the required bound can be written as
$d^{s-1}|H_{jk}^{(l)}|^{q-1}\le\rho^{s-1}$, with $|k|_1=s$.
Square, clear nonzero denominators, and use the rational degree
bounds. The number of real variables for projection is fixed,
since there is no need to introduce one variable per earlier
coefficient.

At fixed $t$ compare two points of this preliminary set with
$1/2\le d/d'\le2$. In Lemma~\ref{l:jets} take the larger
of the two bounds $M_{q-1}$. By \eqref{e:normal} the expression
in parentheses in \eqref{e:stability} is at most
$C\max(d,d')$, and $M^{q-1}\max(d,d')\le2\rho$. Hence we
have \eqref{e:ann} with
\[
                          \eta=C_1^q\rho
\]
for a fixed $C_1\ge1$ independent of $A_0$. Choose
$A_0>\log C_1+1$. By Lemma~\ref{l:joint}, even after summing
over the preliminary boxes, only $q^{O(1)}\eta^{-d_*}$ pairs
of $t,Y$ grid boxes need be considered.

For each such pair in a given preliminary box the possible
multipliers have diameter $O(\eta)$ by \eqref{e:normal}.
The chance, given lower degrees, that the random degree $q$
coefficients are within $C\rho$ of the $Y$ box is
$O(\eta^{2rb})$. This test uses fixed grid boxes. Whether to
include a box pair is a semialgebraic predicate of the finitely
many lower coefficients, by projection. Consequently, for each
$s\ge0$ with $s>d_*-2rb$, the expected total cost at degree $q$,
charging $(C_2\eta)^s$ per surviving pair and summing also over
$v$, is at most
\begin{equation}\label{e:jointcost}
                      q^{O(1)}\eta^{s+2rb-d_*}.
\end{equation}
The exponent is positive. In particular no discretization of
the unbounded quantity $-\log d$ contributes to the estimate.

\subsection{Conclusion of Theorem~\ref{t:g}(ii)}
The summability of \eqref{e:jointcost} gives the same two
dimension bounds and the same empty-set conclusions as in
Section~\ref{s:end} for infinitely many occurrences of
\eqref{e:bad}. The observation there about $b=1$ in dimension
two applies since $d_v\le\rho$. Outside these exceptions, at
all sufficiently large degrees and all available indices,
\[
       \log^+ \frac{1}{|\lambda^{v+e_j}-\lambda_j|}
                  \le(q-1)\log M_q+A_0q+O(1).
\]
Since $M_q$ is nondecreasing, taking the maximum over degrees
up to $q$ gives \eqref{e:inverse}. The finitely many earlier
nonzero divisors only affect the constant. Division by
$q\log q$ proves the lower bound on $\gamma$.
\hfill$\square$

The proofs of Theorem~\ref{t:random} and \eqref{e:inverse} only
need one tested coefficient per available component at a time.
For instance both proofs also work with one independent scalar
disk variable per component and degree, multiplying
$(z_1+\cdots+z_n)^q$ in that component. The Taylor coefficients
still satisfy an exponential bound, and the tested disk
variables are dilated by factors at least one.
In Section~\ref{s:inverse}, divide each translated prediction
for $(i,k)$ by the multinomial coefficient
$D_k=q!/\prod_\ell k_\ell!$ before using \eqref{e:prelim}.
The tested variable then lies in the unit disk and the error
is at most $C\rho/D_k$. This preserves the format and can
only decrease the oscillation at fixed $t$.

\section{How many different accuracies are possible?}\label{s:jumps}

For the reverse estimate on Gevrey order we need a restriction
on the possible sizes of small divisors. Errors for integral affine forms cannot be
small at arbitrarily many well separated orders of magnitude
when all coefficients are bounded.

\begin{lemma}\label{l:pivot}
Let $w\in\C^n$, $H\ge4$, and let
$u_i=b_i+\sum_j a_{ij} w_j$, $0\le i\le n$, have integer
coefficients bounded in modulus by $H/4$, including the
constants. Set $K_n(H)=H^{3^n}$. The inequalities
\begin{equation}\label{e:separated}
  0<K_n(H)|u_i|<1,\qquad
  K_n(H)|u_j|\le |u_i|\quad (i<j)
\end{equation}
cannot all hold.
\end{lemma}
\begin{proof}
For no variables this follows from integrality. Otherwise
$u_n$ must have a nonzero nonconstant coefficient, say $a_{nt}$.
Eliminate coordinate $t$ by replacing $u_i$, $i<n$, with
\[
                  u_i'=a_{nt}u_i-a_{it}u_n .
\]
Its coefficients are bounded by $H^2/4$ and
\[
          |u_i|/2\le |u_i'|\le H|u_i|/2 .
\]
For the lower bound use $|a_{nt}|\ge1$ and
$H|u_n|\le |u_i|$. Since
$H K_{n-1}(H^2)\le K_n(H)$, the new forms satisfy
\eqref{e:separated} in $n-1$ variables with $H^2$. Induction
proves the lemma.
\end{proof}

\subsection{A consequence for isolated records}
The same elementary observation gives a useful arithmetic
property of $\cS$, independently of the jet estimates. Suppose $J(0)=0$, $J$ is
nondecreasing and finite on the nonnegative integers, and each
positive $J(q)$ is $-\log|u|$ for some integral affine form
in the fixed coordinates $w$ with coefficients of size at
most $e^{Cq}/4$, $C\ge4$.
\begin{proposition}\label{p:jump}
If $\limsup J(q)/q=\infty$, there are arbitrarily large $q$
satisfying
\begin{equation}\label{e:jump}
                  J(q)>R\max(q,J(q-1))
\end{equation}
for each $R\ge2$.
\end{proposition}
\begin{proof}
Take arbitrarily large $Q$ with $J(Q)>(R^2)^n X$, where
$X=3^n C Q$. For $0\le i\le n$ take the first $q_i$ with
$J(q_i)>t_i=(R^2)^i X$. If
\[
             J(q_i)>R\max(X,J(q_i-1))
\]
for any $i$, this gives \eqref{e:jump} with $q_i\le Q\le X$,
and $q_i$ tends to infinity since $J(q_i)>X$.
Otherwise $t_i<J(q_i)\le Rt_i$. Since $Rt_i+X\le t_{i+1}$,
these values give \eqref{e:separated} for $H=e^{CQ}$, a
contradiction.
\end{proof}

For nonresonant $\lambda$ set $J(0)=J(1)=0$ and, in the
logarithmic coordinates $w=x+i y$, use
\begin{equation}\label{e:J}
 J(q)=\max_{\substack{2\le |k|_1\le q,\ 1\le j\le n\\ l\in\Z}}
          \logs\big(1/|(k-e_j)\cdot w-l|\big).
\end{equation}
Only $|l|=O(q)$ can give positive values in a bounded chart.
Here the actual multi-indices are used, with no need to reduce
a plane to primitive data. We have
\begin{equation}\label{e:JL}
                 |L(q)-J(q)|\le C_0\qquad(q\ge2).
\end{equation}
Indeed, for $d$ the distance from $(k-e_j)\cdot w$ to $\Z$,
the size of $|\lambda^k-\lambda_j|$ is comparable to $d$
when $d$ is small, and bounded below when $d$ is bounded
away from zero. The constants are uniform on the patch, by
periodicity and the behaviour of the exponential at both ends
of the imaginary axis. The estimate of the coefficients required
in Proposition~\ref{p:jump} follows even with a linear bound.

In particular, for every $\lambda\in\cS$ and every large fixed
$R$ there are arbitrarily large $q$ as in \eqref{e:jump}.
For such a $q$, write $a=\lfloor J(q)\rfloor$ and
$\Delta=e^{-a}$. There are $j$ and $k$ with $|k|_1=q$,
$v=k-e_j$ and $l\in\Z$ such that
\begin{align}
  |v\cdot w-l|&\le\Delta,\qquad
       q\le(a+1)/R,\qquad |l|\lesssim q,\label{e:indicator}\\
  \Omega(\lambda,q-1)&\ge c \exp(-(a+1)/R).
                                                \label{e:prior}
\end{align}
Strict increase of the record forces the new degree $q$.
The comparison in Section~\ref{s:jets} makes it unnecessary
to restrict the probabilistic estimates to such jumps.

\subsection{Deep groups at a fixed degree}
For an admissible pair $(k,j)$ let
\[
       w(k,j)=\logs(1/|\lambda^k-\lambda_j|).
\]
Fix a nonresonant multiplier with nonzero entries. All constants
in the rest of this section may depend on it.

\begin{lemma}\label{l:groups}
There are constants $D,B$ such that, among $2\le |k|_1\le N$,
the values $w(k,j)>D\log N$ can be covered by at most
$h(\lambda)$ intervals of length $B\log N$, for every large $N$.
\end{lemma}
\begin{proof}
In a fixed logarithmic chart the corresponding affine errors
$u=(k-e_j)\cdot z-l$ have
$-\log|u|=w(k,j)+O(1)$, with integer coefficients bounded by
$C N$. Choose $H=4 C N$, increasing $C$ if needed.
Lemma~\ref{l:pivot} shows that at most $n$ of the deep values
are mutually separated by more than $B\log N$ for $D,B$
large. Selecting repeatedly the smallest remaining value and
covering to its right proves the bound with $n$.

For completeness, off the torus even $n$ such separated values
are impossible. The corresponding integer rows $k-e_j$ must be
independent. Otherwise there is a nonzero integer relation
with coefficients $O_n(N^n)$, by choosing a maximal independent
subfamily and using minors. The same combination of the errors
is an integer of modulus less than one, hence zero. Its largest
contributing error dominates the rest for $B$ sufficiently large,
a contradiction. The inverse of the resulting square matrix has
norm $O_n(N^{n-1})$ by integrality of its determinant. Taking
imaginary parts now gives $|\operatorname{Im}z|\lesssim
N^{n-1-D}$, impossible at the fixed point.
\end{proof}

\section{Contracting a composition tree}\label{s:tree}

\subsection{The expansion}
Fix a nonresonant $\lambda\in(\C^*)^n$ and a single germ.
Iteration of \eqref{e:jet} gives a sum over rooted ordered trees.
Leaves are labelled by coordinate variables. At a vertex of
output type $j$ choose a term $c_{jk}z^k$ of $g_j$. Its
$|k|_1\ge2$ children, ordered in fixed coordinate blocks, have
the types prescribed by $k$. A child is either a leaf of its
type or another vertex of that output type. Let $K(u)$ count
the leaf types below an internal vertex $u$, and $j(u)$ be its
output. Its factor in the product is
\[
                    \frac{c_{jk}}{\lambda^{K(u)}-\lambda_j}.
\]
Summing the products over trees with the prescribed root and leaf
counts gives exactly the corresponding coefficient of $H$.
The ordered slots account for the multiplicities in products
of power series.

At degree $N$ there are $N$ leaves and at most $N-1$ internal
vertices. The number of labelled trees is at most $C^N$, by
coding a plane tree by its contour walk and recording the types.
The product of numerator bounds is also at most $C^N$ since the
sum of the arities equals the edge count. It remains to bound
\[
             \sum_u w_u,\qquad w_u=w(K(u),j(u)).
\]

\subsection{Removing several subtrees at once}
Mark any set of internal vertices. For a marked $u$ let $V(u)$
consist of its nearest marked descendants, that is, those with
no intervening mark. Replace each such subtree by a single leaf
of its output type. The new leaf counts are
\begin{equation}\label{e:cut}
  K'(u)=K(u)-\sum_{v\in V(u)}K(v)+\sum_{v\in V(u)} e_{j(v)}.
\end{equation}
They are nonnegative, and $d_u=|K'(u)|_1-1\ge1$, since the
children of $u$ still contribute at least one leaf each. The
arithmetic of this operation is
\begin{align}
 d_u&=(|K(u)|_1-1)-\sum_{v\in V(u)}(|K(v)|_1-1),\notag\\
 \sum_{u\ {\rm marked}}d_u&\le N-1,\label{e:debit}\\
 \lambda^{K'(u)-e_{j(u)}}&=
      \lambda^{K(u)-e_{j(u)}}\prod_{v\in V(u)}
                              (\lambda^{K(v)-e_{j(v)}})^{-1}.
                                                    \label{e:ratio}
\end{align}
The sum telescopes to the outermost marked subtrees. The last
identity retains a legal numerator even at a branching vertex.

We will use two consequences. First, the number of vertices
with $w_u\ge T$ is $o(N)$ as $T\to\infty$, uniformly in the
trees and $N$ in the sense that their proportion tends to zero.
Indeed, mark them. At a mark with at most one marked child,
\eqref{e:ratio} gives $w(K'(u),j(u))\ge T-O(1)$.
For each fixed $J$ this forces $d_u\ge J$ for sufficiently
large $T$, by nonresonance. There are at most $(N-1)/J$
such marks and no more branching marks than terminal ones in
the marked forest. Consequently the sum over $w_u\le D\log N$
is $o(N\log N)$ for fixed $D$, by first splitting at fixed $T$.

Second, if all marks have $w_u\ge T$ with $T\ge 2\log N+C$,
\eqref{e:ratio} gives
\begin{equation}\label{e:contract}
                       w(K'(u),j(u))\ge T-\log N-O(1).
\end{equation}
In fact all the factors before inversion differ from one by
at most $C_\lambda e^{-T}$, and there are at most $N$ of them
including the numerator. The product differs from one by at
most $C'_\lambda N e^{-T}$, for example by telescoping.

\subsection{Proof of Theorem~\ref{t:g}(i)}
Increase $D$ in Lemma~\ref{l:groups} as necessary. Partition
the deep vertices by its intervals. In one group mark all its
vertices. By \eqref{e:contract}, with $T$ the least accuracy
in the group, each mark satisfies
\[
                  w_u\le L(d_u+1)+O(\log N).
\]
There are $o(N)$ marks. With
\[
                     W_N=\max_{2\le p\le N} L(p)/(p-1)
\]
we have proved the uniform estimate
\begin{equation}\label{e:tree}
                    \sum_u w_u\le
          h(\lambda)(N-1) W_N+o(N\log N)
\end{equation}
by \eqref{e:debit} separately in each group.
Since $\limsup W_N/\log N=\alpha$, the expansion proves (i).
The argument works for a fixed finite list by taking a maximum.
\hfill$\square$

\subsection{Proof of Corollary~\ref{c:gev}}
If $S_{\rm G}(B)<\infty$, then $\alpha=0$ outside a set of zero
cost. Indeed for each rational $c>0$ use the single-plane argument
of \eqref{e:single} with $T=c Q\log(eQ)$, then \eqref{e:max}.
By Theorem~\ref{t:g}(i) this suffices for every analytic germ.

When $S_{\rm G}(B)=\infty$, the proof of \eqref{e:slow} allows
$T_Q/(Q\log(eQ))\to\infty$ with $T_Q\le Q^2$ eventually.
Use the same proof as in Section~\ref{s:lower}, with open
constraints $\Omega(\lambda,M)<e^{-a M\log(eM)}$ for some
$M\ge a$. Thus the divergent conclusions hold on $\alpha=\infty$.
Remove the exceptional set of Theorem~\ref{t:g}(ii) and its
preimages as in Section~\ref{s:end}. The remaining solutions
satisfy $\gamma=\infty$. For \eqref{e:log} the summands at
$Q=2^j$ are comparable to $j^{-(n+1+b)}$ at large $j$,
giving the stated cutoff.
\hfill$\square$

\section{Upper bounds for the joint level sets}\label{s:dim}

A point of $E(a,b)$ with $j=\lceil b/a\rceil$ satisfies
$b>(j-1)a$. For each sufficiently large fixed $D$ there must
be arbitrarily large $N$ with $j$ linearly independent normals
$k-e_i$ having $2\le |k|_1\le N$ and $w(k,i)>D\log N$.
Otherwise the separation argument in Lemma~\ref{l:groups}
uses at most $j-1$ groups, by the integer relation argument
there. Equation \eqref{e:tree} would give $b\le(j-1)a$.
Emptiness outside the ranges in Theorem~\ref{t:spectrum} already
follows from Theorem~\ref{t:g}(i).

Work in bounded logarithmic coordinates, and on the real slice
for the torus. Each tuple of $j$ such normals and integer
intercepts has an exact intersection of real dimension
$p=n-j$ on the slice or $p=2(n-j)$ in the full space.
Our point lies within $O(N^{j-1-D})$ of this intersection.
Indeed solve in the coordinates of a nonzero $j$-rowed minor,
using its integer determinant and the cofactor bound. There
are $O(N^{j(n+1)})$ choices of data in the patch. For $s>p$
the corresponding tubular covers have total $s$-cost at most
\[
                 C N^{j(n+1)+(j-1-D)(s-p)}
\]
at degree cutoff $N$, summable if $D$ is large enough.
This gives both upper bounds. It remains to show that the
independent approximations can act on a \emph{single} coefficient
with their full combined strength.

\section{Nested resonances at prescribed heights}\label{s:build}

\subsection{Coordinates for the construction}
Fix the integer $j$ in the range of one of
\eqref{e:reallevel}--\eqref{e:complexlevel}, and an open set of
the kind specified there. Write $\lambda_i=e^{2\pi i z_i}$.
We choose nonnegative integer columns $b_1,\ldots,b_j$ and
write $B u=\sum_{i=1}^j u_i b_i$. In both cases
\begin{equation}\label{e:saturated}
          (\operatorname{span}_{\R} B)\cap\Z^n=B\Z^j .
\end{equation}
Each $b_i$ has strictly positive $i$-th entry and, among
coordinates $1,\ldots,j$, has no nonzero entries after $i$.

On the torus use $b_i=e_i$ and real coordinates $z$.
In a mixed open set take a centre with $\operatorname{Im}z$
proportional to a nonzero integer vector $a'$ with all entries
nonzero. After a permutation the entries at $n,1$ have opposite
signs. Use the integer kernel of $a'$ on coordinates
$n,1,\ldots,j$. First take the primitive positive relation
on $n,1$. At step $i\ge2$ take the least positive integer $d_i$
such that $d_i a'_i$ is in the integer span of the earlier
entries. Complete it to an integer relation with $i$-th entry
$d_i$. By adding sufficiently many copies of the sum of earlier
columns we can make every earlier entry positive. The sum
includes a positive entry at each earlier coordinate, including
$n$. This constructs $b_i$. Elimination starting at $j$ proves
\eqref{e:saturated}, since the possible entries at each pivot
form the subgroup generated by $d_i$.

Use coordinates $(B^t z,y)$, where $y$ denotes the remaining
$n-j$ coordinates $z_{j+1},\ldots,z_n$. This is an invertible
linear change with rational inverse. We restrict to a small closed
product box
\begin{equation}\label{e:xy}
           B^t z=x\in\R^j,\qquad y\in Y
\end{equation}
with $x$ in a real box of positive volume. Here $Y$ is a box
of positive volume in $\R^{n-j}$ or $\C^{n-j}$, respectively,
with the one-point convention in dimension zero. This is possible
in the mixed case since $B^t\operatorname{Im}z=0$ at our chosen
centre. The multiplier map on this product is bi-Lipschitz
after shrinking.

For each \emph{fixed} $x$, almost every $y$ has the following
property. All normals $u\in\Z^n$ outside $\operatorname{span}_{\R}B$
satisfy
\begin{equation}\label{e:others}
                |\lambda^u-1|\ge c(x,y)(1+|u|_1)^{-C}.
\end{equation}
Indeed $u\cdot z$ has a nonzero rational coefficient of a
$y$ coordinate with denominator bounded by a fixed constant.
Integration over its real part shows that the probability of
an error below $\delta<1/2$ is $O(\delta)$, uniformly in $u$,
by reduction modulo one. Sum over $u$ using $C>n+1$ and
discard also exact equalities. We will not need a single
exceptional set in $y$ for all $x$ in this step.

\subsection{One finite stage}
Take $A=2^t$ large, $t$ an integer, and let $m_0$ be the smallest
odd integer $\ge t$. The following vectors are in $\Z^j$.
Starting from $A_1=A$ and $w_1=v_1=Ae_1$, set
\begin{equation}\label{e:rec}
 \begin{split}
 p_i&=|B v_i|_1,\qquad
 A_{i+1}=\text{least power of two at least }p_i,\\
 w_{i+1}&=m_0 e_i + A_{i+1} e_{i+1},\qquad
 v_{i+1}= w_{i+1}+m_0 v_i .
 \end{split}
\end{equation}
Stop at $p_j$, and put $N_A=p_j+1$.
As $A\to\infty$, for fixed $j,B$,
\begin{equation}\label{e:heights}
               p_i\sim |b_1|_1 A m_0^{i-1}.
\end{equation}
The choice $A_{i+1}\ge p_i$ will be needed to prevent a
shorter vector from seeing the $i$-th accuracy.

For instance, take $n=3$, $j=2$ and $a'=(2,3,-5)$ in the mixed
case. The columns $(5,0,2)$ and $(1,1,1)$ work. At $A=4$,
$m_0=3$ we get $p_1=28$, $A_2=32$, $v_2=(15,32)$ and
$p_2=201$. On the torus with $B=I$, the first two vectors
would instead be $v_1=(A,0)$ and
$v_2=(m_0(A+1),A)$ in their first two coordinates.

Choose a fixed integer $J\ge2$ and numbers
$s_i\in[1/J,J]\cap t^{-1}\Z$. Put
\[
                  E_i=s_i p_i\log p_i,\qquad
                  \delta_i=e^{-E_i}.
\]
Consecutive ratios $E_{i+1}/E_i$ tend uniformly to infinity.
Take a rational centre $x^0$ with
\begin{equation}\label{e:rcentre}
       w_i\cdot x^0\in\Z\quad(1\le i\le j),\qquad
                  A x_1^0\ \text{odd}.
\end{equation}
Such centres approximate any given target to within $O(1/A)$,
by solving successively in coordinates $1,\ldots,j$.
There are at least two choices within this bound, using distinct
odd numerators at the first step. There are only $A^{O(1)}$
choices in a fixed bounded box.

The reduced denominator of $x_i^0$ is exactly $A_1\cdots A_i$.
This follows inductively from
$A_i x_i^0\in\Z-m_0 x^0_{i-1}$ and oddness of $m_0$.
The lattice
\[
                 \mathcal L=\{u\in\Z^j:u\cdot x^0\in\Z\}
\]
has this last index $A_1\cdots A_j$, hence is generated by
the $w_i$ by their determinant, equivalently by the $v_i$.
Now take the unique adjusted centre $x^*$ with
\begin{equation}\label{e:adjust}
                  v_i\cdot(x^*-x^0)=\delta_i
                        \qquad(1\le i\le j).
\end{equation}
Its displacement is at most $A^{O(1)}e^{-E_1}$ by minors.

\subsection{Limits and the size of every divisor}
Pass from each adjusted centre to a new stage with base $A'$
the smallest power of two at least
\begin{equation}\label{e:next}
                          \exp(N_A^3 E_j).
\end{equation}
Approximate $x^*$ by the next rational centre as above and
continue. Starting well inside the initial box at sufficiently
large $A$, the limit $x$ belongs to it, and
$|x-x^*|\lesssim1/A'$ at every stage. In particular
\[
         v_i\cdot(x-x^0)=(1+o(1))e^{-E_i}>0
\]
uniformly at large stages. For any prescribed positive limits
$\sigma_i$ in the interior of $[1/J,J]$ we can take $s_i\to
\sigma_i$ by rounding. There are uncountably many resulting $x$,
since the two choices at each stage differ in the first
coordinate by at least $2/A$ before the much smaller adjustment
and tail.

Here are precise bounds for $0<|B u|_1\le 3e^{E_1/4}$, with
$u\in\Z^j$. They hold at $x$ and at $x^*$.
If $u\notin\mathcal L$, the distance of $u\cdot x$ to an
integer is at least $1/(2A_1\cdots A_j)$ by the displacement
bound and injectivity of $B$. If $u=\sum c_i v_i$ is in
$\mathcal L$, with first and last nonzero coefficients at
$r,l$, respectively, then
\begin{equation}\label{e:lattice}
 \begin{split}
   \log\frac{1}{|e^{2\pi i u\cdot x}-1|}
                  &= E_r-\log|c_r|+O(1),\\
                        |B u|_1&\ge p_r.
 \end{split}
\end{equation}
Indeed $|c_i|\le A^{O(1)}|Bu|_1$ by minors. The later terms
in the error are $o(e^{-E_r})$, and the whole error before
reduction modulo one tends to zero. If $l=r$ the height bound
is immediate. If $l>r$, the $l$-th entry of $B u$ has modulus
at least $A_l$, by triangularity. This is at least $p_r$.
These arguments also apply at the adjusted centre using
\eqref{e:adjust} directly.

To see the problem with setting all $A_i=A$, take $B=I$ in
dimension three. Then $w_3=v_3-m_0v_2$ has height $A+m_0$
and error $\delta_3-m_0\delta_2$ at $x^*$. This gives a loss
$E_2-\log m_0+O(1)$ already at degree $A+m_0+1$, far below
$p_2\sim A m_0$.

Fix a $y$ satisfying \eqref{e:others} for our limit $x$.
At a divisor of degree $p$ with normal $u'=k-e_i$, the height
satisfies $p-1\le |u'|_1\le p+1$. In the span of $B$, use
\eqref{e:saturated} to write $u'=B u$. For any large $p$
take the stage with
\[
                             A\le p+1<A'.
\]
Up to $p+1\le 3 e^{E_1/4}$ the estimates just proved apply.
For larger $p+1<A'$ use the next rational centre. Its lattice
cannot contain $u$ by the height bound at that stage. Thus the
logarithmic loss is $O(\log A')=O(N_A^3 E_j)$ in this gap,
which is $o(p)$. Every fixed nonzero normal also avoids exact
equality by taking $A$ larger than its height. We have proved
nonresonance and
\begin{equation}\label{e:alphamax}
                      \alpha=\max_i \sigma_i .
\end{equation}
For the lower bound use the legal exponents $B v_i+e_i$.
For the upper bound \eqref{e:lattice} forces $p+1\ge p_r$ for
a loss of size $E_r+O(1)$ from above. The running maximum in
\eqref{e:omega} leaves the upper limit unchanged.

\section{Adding the losses on a single tree}\label{s:sharp}

\subsection{An upper bound adapted to the construction}
For every analytic germ at each multiplier just constructed,
\begin{equation}\label{e:summ}
                         \gamma\le\sum_{i=1}^j\sigma_i .
\end{equation}
Consider trees of degree $N$ and take the stage with
$A\le N+1<A'$. If $N+1>3 e^{E_1/4}$ use \eqref{e:tree}.
The bounds of the previous section give
\[
    W_N\lesssim \log A+\frac{N_A^3 E_j}{e^{E_1/4}}
                                  =o(\log N)
\]
in this gap. For degrees below $A$ use
\eqref{e:alphamax}. For larger degrees use \eqref{e:lattice}
up to the gap, then the next rational centre. The bound for
the other normals in \eqref{e:others} contributes only $O(1)$
to $W_N$.

Suppose then $N+1\le 3e^{E_1/4}$. Mark the vertices with
$w_u>D\log N$, with $D$ sufficiently large and fixed. By
\eqref{e:others} and the estimates off $\mathcal L$, their
normals all come from the lattice of this stage. Assign them
to the groups given by their first nonzero index $r$ in
\eqref{e:lattice}. In group $r$ we have
\[
                     E_r-O(\log N)\le w_u\le E_r+O(1).
\]
Contract each group separately as in \eqref{e:cut}. The new
normal at a mark is a difference of lattice vectors, hence is
in $B\mathcal L$ and nonzero by $d_u\ge1$. For $r>1$ the
new loss is at least $E_r-O(\log N)$ by \eqref{e:contract},
which exceeds $E_{r-1}+O(1)$ since $\log N=O(E_1)$.
Thus its first index is at least $r$, also trivially for $r=1$.
By \eqref{e:lattice} this gives $d_u\ge p_r-2$.
Equation \eqref{e:debit} bounds the number of marks in the
group by $(N-1)/(p_r-2)$. A nonempty group has $p_r\le N+1$.
Its contribution is therefore at most
$(\sigma_r+o(1))N\log N$. The unmarked contribution is
$o(N\log N)$ as before. This proves \eqref{e:summ}.

\subsection{A coefficient that sees every group}
For the lower bound first work at the \emph{finite} adjusted
centre $x^*$ with any fixed $y$ for which the divisors through
degree $N_A$ are nonzero. Take $A$ large enough that all the
following degrees are above the prescribed initial jet.
For $1\le i\le j$ select the coefficient in component $i$ at
multi-index $B w_i+e_i$. Regard the degree $N_A$ coefficient
\begin{equation}\label{e:target}
                          H_{j,B v_j+e_j}
\end{equation}
as a polynomial in the $j$ selected random disk variables $X_i$,
with the other random coefficients fixed. Set $r_i=m_0^{j-i}$.
The coefficient $P_A$ of $\prod_i X_i^{r_i}$ is independent
of all other nonlinear coefficients, including the prescribed
ones. Indeed each vertex consumes its arity minus one, and
\begin{equation}\label{e:weight}
          \sum_i r_i |B w_i|_1=|B v_j|_1=N_A-1 .
\end{equation}
Here the first equality uses nonnegativity and
$v_j=\sum_i r_i w_i$. No room is left for any additional
vertex, or for choosing the fixed translation in a selected
coefficient.

\begin{lemma}\label{l:onecoeff}
Uniformly over the finite choices at this stage,
\begin{equation}\label{e:maincoeff}
                 \log |P_A|\ge
                       \sum_i r_i E_i-o(p_j).
\end{equation}
\end{lemma}
\begin{proof}
In the contributing trees every internal vertex has one of the
selected types, with the indicated arity and prescribed input
types. In a subtree rooted at type $i$ only types $\le i$
can occur internally, by triangularity. A slot of a passive
type must remain a leaf. If this subtree uses $a_l$ vertices
of type $l$, its normal is
\begin{equation}\label{e:subtree}
              B\sum_{l\le i}a_l w_l
               = B\sum_{l\le i}(a_l-m_0 a_{l+1}) v_l,
                \qquad a_{i+1}=0 .
\end{equation}
This follows by counting input and output slots. In particular
the last index is $i$ since $a_i\ge1$. The first index is
at most $i$.

Call a vertex balanced when its first index is $i$ as well.
Its denominator is then
\[
               \lambda_i\big(e^{2\pi i a_i\delta_i}-1\big).
\]
All trees have the same counts $r_i$ of vertices of each type.
A tree with every vertex balanced exists with $a_i=1$ at every
root of type $i$ in \eqref{e:subtree}. Build it recursively,
placing $m_0$ copies of the preceding tree in slots of type
$i-1$ and leaving all other children as leaves. There are
at least $m_0$ such slots by \eqref{e:rec}. The first tree is
just a type one vertex with leaves. The leaf count at each step
is $B v_i+e_i$.

The total number $T=\sum r_i$ of internal vertices is
$(\log A)^{O(1)}$. For any tree with all vertices balanced the
phase of its product of inverse denominators differs by $o(1)$
from that of $\prod_i (i_{\C}\lambda_i)^{-r_i}$, where
$i_{\C}=\sqrt{-1}$. Indeed each angle error is at most
$\pi T\delta_1$, since all the $\delta_i$ are positive.
The constructed tree alone has modulus at least
$\exp(\sum r_i E_i-O(T))$, so their sum has at least half
this modulus for large $A$.

An unbalanced vertex of type $i$ has first index $l<i$.
By \eqref{e:lattice} its inverse denominator has logarithm
at most $E_l+O(1)\le E_i-E_1/2$. At every other vertex the
upper bound is $E_i+O(1)$ for its own type. There are at most
$(C N_A)^{O(T)}$ contributing trees, since one can specify
the ordered internal tree, its types and the input slots used
by its edges. Its remaining leaves are forced. Thus all
unbalanced terms together have modulus at most
$\exp(\sum r_i E_i-E_1/2+O(T\log N_A))$. This is negligible
since $T\log N_A$ is only polynomial in $\log A$.
This proves the lemma.
\end{proof}

\section{One sample for the whole dimension spectrum}\label{s:all}

\subsection{Testing a finite centre}
We use a simple polynomial estimate. For a polynomial $P$ in
$j$ independent uniform complex disk variables of degree at
most $D\ge1$ in each variable, with a specified nonzero
coefficient $c$, one has
\begin{equation}\label{e:polyprob}
       \PP(|P|<|c|e^{-u})\le
                       16 j D e^{-2u/(jD)}
                  \qquad(u/(jD)>\log 4).
\end{equation}
In one variable, factor into a leading coefficient times
$\prod_l(X-z_l)$. Each coefficient has modulus at most
the leading modulus times $\prod_l(1+|z_l|)$. A small value
forces $|X-z_l|\le(1+|z_l|)e^{-u/D}$ for some $l$, hence
$|z_l|\le2$. The disk area bound proves the estimate. Constant
polynomials require no test. In several variables let $P_i$ be the polynomial after
extracting the first $i$ specified powers, so $P_0=P$ and
$P_j=c$. If the event in \eqref{e:polyprob} holds then for some
$i<j$,
\[
                 |P_i|<e^{-u/j}|P_{i+1}|.
\]
For each $i$ use the one-variable estimate conditionally on
all but variable $i+1$, then take the union. This argument
also covers zeros of the intermediate polynomials.

In \eqref{e:target} the degree in each selected variable is at
most $p_j/A$ by the same arity count as in \eqref{e:weight}.
Use $D=\lceil p_j/A\rceil$ and $u=p_j$. By \eqref{e:polyprob}
the probability that
\begin{equation}\label{e:success}
             |H_{j,Bv_j+e_j}|\ge |P_A|e^{-p_j}
\end{equation}
fails at the finite centre is at most
$(\log A)^{O(1)}e^{-cA}$. This holds with all other random
coefficients fixed, provided the divisors through degree $N_A$
are nonzero. We test the centre only if they are all at least
$e^{-2E_j}$ in modulus.

At each dyadic $A$ there are only polynomially many choices of
$x^0$ and of the grid vector $(s_i)$. The probability bounds
are therefore summable over \emph{all} finite centres.
For each fixed $y$, almost surely \eqref{e:success} holds for
all sufficiently large stages at every tested centre.
The events are Borel since they involve only finitely many
rational evaluations on the sets where the denominators are
bounded away from zero. Fubini gives an event of probability one
on which, for almost every $y$, the assertion holds for the whole
list of finite centres. Intersect over $J$, the finitely many
choices of $j$ and the two types of patches, and countably many
boxes chosen inside a countable basis of open sets.
This event is independent of the real numbers $\sigma_i$.

\subsection{Transport to every limiting choice}
Fix a sample in that event. Choose any path of stages as in
Section~\ref{s:build}, giving $x$, and then choose $y$ in the
full-measure set for the finite tests and in the full-measure
set \eqref{e:others} for \emph{this} $x$. At the limit point,
all the divisors through degree $N_A$ are at least
$e^{-E_j-O(1)}$ for large stages. Indeed use \eqref{e:others},
the rational lower bound off $\mathcal L$ and \eqref{e:lattice}.
On the segment to $(x^*,y)$ they remain above $e^{-2E_j}$,
by $|x-x^*|\lesssim1/A'$ and \eqref{e:next}. Derivatives of
the divisors on our compact patch are bounded by $C^{N_A}$.
In particular these finite centres do pass the test on the
divisors.

For clarity, the change in the coefficient \eqref{e:target}
from the adjusted centre to the limit is at most
\[
                  \frac{\exp(O(N_A E_j))}{A'}=o(1).
\]
Indeed differentiate its tree expansion along the segment.
There are at most exponentially many trees, each with at most
$N_A-1$ denominators, and differentiating an inverse costs at
most an additional $C^{N_A}e^{2E_j}$ relative to its modulus.
The numerator bounds are exponential in $N_A$.
Equations \eqref{e:maincoeff} and \eqref{e:success} now give
\[
 \limsup_{A\to\infty}
       \frac{\log |H_{j,Bv_j+e_j}|}{N_A\log N_A}
         \ \ge\ \lim_{A\to\infty}
                       \frac{\sum_i m_0^{j-i}E_i}{p_j\log p_j}
         \ =\ \sum_i\sigma_i
\]
along the path, using \eqref{e:heights}. Together with
\eqref{e:alphamax} and \eqref{e:summ} this yields
\begin{equation}\label{e:jointvalues}
                       \alpha=\max_i\sigma_i,\qquad
                       \gamma=\sum_i\sigma_i .
\end{equation}

\subsection{Completion of Theorem~\ref{t:spectrum}}
Given $a,b$ as in that theorem, take $j=\lceil b/a\rceil$.
For $j=1$ put $\sigma_1=a$. Otherwise choose
$\sigma_i=a$ for $i<j$ and $\sigma_j=b-(j-1)a$, which is
positive and at most $a$. Take $J$ sufficiently large.
For each of uncountably many distinct $x$ obtained by this
construction, \eqref{e:jointvalues} holds for almost every
$y$ in the box. The acceptable $y$ may depend on $x$.
These are disjoint slices of positive Hausdorff measure in
dimension $n-j$ or $2(n-j)$ by the bi-Lipschitz coordinates
\eqref{e:xy}. They may be taken Borel by the stated tests.
A $\sigma$-finite measure space cannot contain uncountably
many disjoint measurable sets of positive measure. This proves
the lower bounds, the local assertions and the failure of
$\sigma$-finiteness, completing the proof.
\hfill$\square$

\par\medskip
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/5349c743ea2147e2f559c697a770c1921e5772fe/brjuno-capacity}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/5349c743ea2147e2f559c697a770c1921e5772fe/brjuno-capacity/Routes.lean}{Formal statements}}\par

\endgroup
\end{document}